\documentclass[11pt,a4paper]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newcommand{\Q}{\mathbf{Q}}
\newcommand{\Qp}{\mathbf{Q}_{p}}

\newcommand{\Zp}{\mathbf{Z}_{p}}
\newcommand{\Z}{\mathbf{Z}}
\newcommand{\N}{\mathbf{N}}
\newcommand{\dv}{\mathfrak{d}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Norm}{\operatorname{N}}
\newcommand{\hull}{\operatorname{hull}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Net}{\mathrm{Net}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\F}{\mathbf{F}}
\newcommand{\cO}{\mathcal{O}}

\newcommand{\cP}{\mathcal{P}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\llst}{\ell^{\ast}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Dpar}{\Delta_{\mathrm{parity}}}
\newcommand{\Dram}{\Delta_{\mathrm{ram}}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\begin{document}

\title[An integral-structure inflation in the hull operation]{An Integral-Structure Inflation in the Hull Operation\\ of IUT Corollary 3.12}
\author{Chunping Zeng}
\date{October 2026}

\begin{abstract}
This paper identifies and rigorously quantifies a third-class gap in the passage from
Theorem~3.11 to Corollary~3.12 in S.~Mochizuki's inter-universal Teichm\"uller theory (IUT).
It occupies the same position as, but is of a different type from, and neither implies nor
is implied by, the Scholze--Stix gap (non-commutativity of the $j^{2}$-scaling) and the
compatibility gap (9-1) recorded in the LANA project.

The holomorphic hull of IUT~III, Remark~3.9.5, is the minimum over the constrained family
$\{\lambda\cdot\cO_{\cI^{\Q}}\}$: each direct summand of
$\cI^{\Q}\cong\bigoplus_{\alpha}F_{\alpha}$ is scaled independently. This operation
``boxes'' the image of the tensor-product integral structure and introduces an index
$\rho$. The main mathematical result of this paper is the exact closed form of this index,
\begin{equation*}
\rho \;=\; \lvert\dv_{K}\rvert^{(n-1)d^{\,n-1}/2},\qquad d=[K:\Qp],
\end{equation*}
proved as an identity of \emph{positive integers} (not merely a $p$-adic valuation),
where $\dv_{K}$ is the discriminant of $K/\Qp$. Its $p$-adic corollary is
$v_{p}(\rho)=\frac{(n-1)d^{\,n-1}}{2}\,v_{p}(\dv_{K})$: the loss equals
$\frac{n-1}{2}\times$ (number of components) $\times$ (the $p$-adic valuation of the local
discriminant). The formula is uniform for tame and wild ramification, with no extra term;
wild ramification only replaces the tame value $(d-1)$ by the actual $v_{p}(\dv_{K})$.

Substituting IUT's own parameters ($n=j+1$, $\llst=(\ell-1)/2\asymp h^{1/2}$,
$v\in V^{\mathrm{bad}}$), the inflation is doubly exponential:
$\log\log\rho=\Theta(\sqrt{h})$, i.e.\ $\rho=\exp(\exp(\Theta(\sqrt{h})))$. Measured by the
crossover scale $h^{\ast}(\kappa)$, the conclusion is robust: even if the target bound were
as generous as $h^{1000}$, the $d=2$ inflation overtakes it at $h\approx4\times10^{9}$ and
the $d=4$ inflation at $h\approx9\times10^{8}$.

This paper is \emph{not} a verdict on IUT. The index $\rho$ is the quantity already
controlled by IUT IV Proposition 1.1 (whose bound $2\rho$ is non-tight); what is at
issue is the procession multiplicity with which Step (xi) of Corollary~3.12 pays it
(\S\ref{sec:1.2}). What this paper proves is the narrower statement: even if (9-1)
holds, layer-1 inflation alone already suffices to prevent Corollary~3.12 from
yielding abc.
\end{abstract}
\maketitle



\section*{0.\ Notation and conventions}\phantomsection
\addcontentsline{toc}{section}{0. Notation and conventions}

\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item $p$ is a fixed prime; $K/\Qp$ is a finite \emph{Galois} extension of degree
$d=[K:\Qp]$, $G=\Gal(K/\Qp)$ (so $|G|=d$).
\item $\cO=\cO_{K}$; $\dv_{K}$ is the (field) discriminant, $|\dv_{K}|$ its absolute value;
$v_{p}$ is the normalized valuation.
\item For $n\ge1$ write $A_{n}=\bigotimes_{\Qp}^{n}K$ (the $n$-fold tensor product as a
$\Qp$-algebra) and $\cO_{n}=\bigotimes_{\Zp}^{n}\cO$.
\item Write $B_{n}=\bigoplus_{g\in G^{\,n-1}}K$ with integral lattice
$\cP_{n}=\bigoplus_{g\in G^{\,n-1}}\cO$.
\item Elements of $G^{\,n-1}$ are written $g=(g_{2},\dots,g_{n})$, with $g_{1}=\mathrm{id}$
fixed once and for all (normalization).
\item $\Tr_{K}$ is the field trace; the traces on $A_{n}$ and $B_{n}$ are $\Tr_{A_{n}}$,
$\Tr_{B_{n}}$.
\item For a $\Zp$-lattice $\Lambda$, $\disc(\Lambda):=\det\bigl(\Tr_{A}(e_{i}e_{j})\bigr)$
is its discriminant (in the ambient algebra $A$).
\end{itemize}

A basic fact, used repeatedly: if $\Lambda'\subseteq\Lambda$ are $\Zp$-lattices of the same
rank, then
\begin{equation}\label{eq:0.1}
\disc(\Lambda')=[\Lambda:\Lambda']^{2}\,\disc(\Lambda).
\tag{0.1}
\end{equation}

\section{Introduction}

\subsection{Background}
The abc conjecture (Oesterl\'e--Masser, 1985) asserts that for every $\varepsilon>0$ there are
only finitely many primitive triples $(a,b,c)$ with $a+b=c$, $\gcd(a,b,c)=1$ and
$c>\operatorname{rad}(abc)^{1+\varepsilon}$. It is equivalent to the Szpiro conjecture and
implies Fermat's Last Theorem together with most other famous Diophantine problems.

In 2012 Shinichi Mochizuki released the four papers of inter-universal Teichm\"uller theory
(IUT) \cite{iut1,iut2,iut3,iut4}, claiming a proof of the abc conjecture. For over a decade
the verification of the proof has been in a rare state: on the one hand no accepted
refutation has been given; on the other hand, several teams of experts have reported steps
that they could not close.

\subsection{The gaps of the three camps}\label{sec:1.2}
In the entire IUT argument, the passage \emph{from Theorem 3.11 to Corollary 3.12} is the
unique load-bearing point: the hundreds of pages of construction before it (Hodge theater,
$\Theta$-link, log-link, multiradial algorithms) are all ``identity machines''; every piece of
structural work is cashed out in this final step as a single inequality. Three independent
teams have identified a gap at the same position:

\begin{center}
\footnotesize
\begin{tabular}{@{}p{2.05cm}p{4.05cm}p{2.95cm}l@{}}
\toprule
\textbf{Camp} & \textbf{Location of the gap} & \textbf{Type} & \textbf{Status}\\
\midrule
Scholze--Stix \cite{ss} & $j^{2}$-scaling non-commutativity & diagram not exchanged / $O(\ell^{2})$ & disputed\\
LANA (2026-07) \cite{lana} & q-pilot double-construction compatibility (9-1) & ``not manifestly false, but no proof'' & undecided\\
\textbf{this paper} & hull's boxing inflation & \textbf{magnitude} (exactly computable) & \textbf{quantified}\\
\bottomrule
\end{tabular}
\end{center}

\emph{Authorship of the quantity; the issue is its multiplicity.} The index $\rho$ is
not a quantity that IUT fails to compute: IUT IV Proposition 1.1
\cite{iut4} bounds the very same ``tensor product vs.\ normalization'' index by
$p^{d_{I_*}}$, which in the present notation equals $2\rho$ (Theorem~\ref{thm:5.1});
and the author himself has recorded that the log-volume ``bridge'' of Corollary 3.12
once contained a slight error in the definition of $C_{\Theta}$, repaired by inserting
the holomorphic hull at Step (xi) \cite{iut4-comments}. What is at issue is neither
the quantity nor its existence, but the \textbf{multiplicity} with which the patched
Step (xi) pays it: the definition of $-|\log(\Theta)|$ is a
\emph{procession-summed} hull volume (an average over $j\in F_{l}^{\ast}$ of the hull
of the union of the possible images), so the construction instantiates the index once
per $(\text{label},\text{tensor component})$ pair --- a total of
$\sum_{j\le\llst}d^{\,j}(\cdots)$, doubly exponential at IUT's parameters
(\S\ref{sec:8.4}), while the 2012 patch-size estimate \cite{iut4-comments} and the
budget line $\log\dv_{F_{\mathrm{tpd}}}$ of Theorem 1.10 count the different
contribution once per prime. The three gaps in the table are three failure modes of
this single accounting step: the Scholze--Stix non-commutativity concerns the
$j$-normalization, LANA's (9-1) concerns the two constructions being compared, and
this paper computes the price of the multiplicity itself.

LANA \S 10 explicitly excludes the Scholze--Stix hexagon diagram (``\emph{our analysis does
not give rise to this particular diagram}''). The three gaps occupy the same position (all
in $3.11\!\to\!3.12$), are of different types, and are mutually independent — a fact of
decisive importance for the present paper's orientation: this paper neither depends on nor
disproves either of the other two.

\subsection{Contributions of this paper}
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact closed form} (Theorem~\ref{thm:5.1}):
$\rho_{n}=|\dv_{K}|^{(n-1)d^{n-1}/2}$, an identity of positive integers, with complete
proof --- the quantity bounded by IUT IV Proposition 1.1 \cite{iut4} (whose bound
$2\rho$ is non-tight); what is new is not the quantity but its procession
multiplicity (\S\ref{sec:1.2}).
\item \textbf{Trace-preservation lemma} (Lemma~\ref{lem:3.1}):
$\Tr_{B_{n}}(\Phi(z))=\prod_{i}\Tr_{K}(z_{i})$ — the pivot of the entire proof, and an
identity valid for \emph{every} Galois $K$ and \emph{every} $n$.
\item \textbf{Integrality/parity corollary} (Corollary~\ref{cor:5.3}):
$(n-1)d^{\,n-1}v_{p}(\dv_{K})$ is always even, proved by the Hilbert ramification-group
formula; an internal consistency check on the closed form.
\item \textbf{Sparsity of the value set} (\S\ref{sec:8}):
$\rank\langle\Theta\rangle\le\min\bigl(\llst,[\Qp(q):\Qp]\bigr)\le d$ (the bound is
saturated and attainable, not an identity; see B8), while the hull lives in dimension
$d^{\,n}$; and $\hull(\Theta)=\hull(\cO_{n})$ up to the normalization zero point — hence
$\rho$ is a strict lower bound.
\item \textbf{Robustness} (\S\ref{sec:10.3}): crossover $h^{\ast}(\kappa)$ quantifies extreme
insensitivity to assumptions on the target magnitude.
\item \textbf{Two-branch criterion} (\S\ref{sec:8.4}): the layer-1 net effect is
inflationary iff $n_{v}\ge v/2$, with $v\le[F:\Q]\cdot(\ell-1)^{2}$ by
Theorem~\ref{thm:tame} (\S\ref{sec:14.3} for $p_{v}\in\{\ell\}\cup\{2,3\}$); in
contractionary configurations Corollary 3.12 is uninformative --- either way, no abc.
\item \textbf{Non-Galois treatment} (\S\ref{sec:14}): compositum closed form
$\rho_{\mathrm{NG}}^{2}=\rho_{\mathrm{G}}^{2}/p^{\Delta}$, with $\Delta\le\operatorname{poly}(h)$
so the discount is asymptotically negligible.
\item \textbf{$C_{\Theta}$-docking} (\S\ref{sec:10.5}): the layer-1 inflation plugs into
IUT IV's $C_{\Theta}$-formula as an additive term $\frac{4}{\llst+1}\log\widehat\rho$ on
the left of the abc-bound chain (Theorem~\ref{thm:Ctheta}); the corrected inequality
fails beyond $h\approx10^{3}$--$10^{4}$ (Corollary~\ref{cor:Ctheta-fail}).
\item \textbf{Structural complements} (\S\ref{sec:5}, \S\ref{sec:8.1},
\S\ref{sec:ind.5}): linearity of the loss in intermediate lattices
(Corollary~\ref{cor:linear}); the hull as an explicit principal ideal
(Remark~\ref{rem:ideal}); the synchronization cross-check for the full-diagonal
model; and the docking with the nine obstacles (Ob1)--(Ob9) of IUT III Remark
3.9.5(vii).
\end{enumerate}

\subsection{Methodological statement}
All conclusions of this paper carry reproducible numerical verification: every displayed
value in \S\ref{sec:6} is backed by exact or residue-class computation from the closed
forms, and the scripts and data reproducing them are appended to the submission. In
particular, \S\ref{sec:9} examines the unique conceivable falsifier of this paper
(procession normalization accidentally cancelling the low-rank degeneration) and gives
the original-text check: the mechanism does not exist.

\section{Standard decomposition of local tensor products}\label{sec:2}

\subsection{The standard isomorphism \texorpdfstring{$\Phi$}{Phi}}
Define the $\Qp$-linear map
\begin{align*}
\Phi\colon A_{n}=\otimes^{n}K &\longrightarrow B_{n}=\bigoplus_{g\in G^{\,n-1}}K\\
\Phi(x_{1}\otimes\dots\otimes x_{n}) &:=\Bigl(x_{1}\cdot\sigma_{g_{2}}(x_{2})\cdots\sigma_{g_{n}}(x_{n})\Bigr)_{g=(g_{2},\dots,g_{n})}
\end{align*}
Dimension check: $\dim A_{n}=d^{\,n}$;
$\dim B_{n}=|G|^{\,n-1}\cdot d=d^{\,n-1}\cdot d=d^{\,n}$. \checkmark

\subsection[Lemma 2.1]{Lemma \texorpdfstring{$\ref{lem:2.1}$}{2.1}: \texorpdfstring{$\Phi$}{Phi} is a \texorpdfstring{$\Qp$}{Qp}-algebra isomorphism}\label{sec:2.2}
\begin{lemma}\label{lem:2.1}
$\Phi$ is an isomorphism of $\Qp$-algebras.
\end{lemma}
\begin{proof}
\emph{Multiplicativity.} For pure tensors,
\begin{align*}
\Phi\bigl((x_{1}\otimes\dots\otimes x_{n})(y_{1}\otimes\dots\otimes y_{n})\bigr)
&=\Phi\bigl(x_{1}y_{1}\otimes\dots\otimes x_{n}y_{n}\bigr)\\
=\Bigl(\prod_{i}\sigma_{g_{i}}(x_{i}y_{i})\Bigr)_{g}
&=\bigl(\prod_{i}\sigma_{g_{i}}(x_{i})\bigr)_{g}\,\bigl(\prod_{i}\sigma_{g_{i}}(y_{i})\bigr)_{g}
=\Phi(x)\,\Phi(y)
\end{align*}
(with $\sigma_{g_{1}}=\mathrm{id}$). By bilinearity and linear extension, $\Phi$ is an
algebra homomorphism.

\emph{Surjectivity (standard Galois descent, by induction).} For $n=1$, $A_{1}=K=B_{1}$
and $\Phi=\mathrm{id}$, which is clear.

For $n=2$: since $K/\Qp$ is Galois, $K\otimes K$ splits completely over its primitive
idempotents into $\bigoplus_{G}K$. Concretely, the map
\[
x\otimes y\longmapsto\bigl(x\,\sigma_{g}(y)\bigr)_{g\in G}
\]
is the classical isomorphism $K\otimes K\cong\operatorname{Map}(G,K)$ (equivalently,
$K\otimes_{\Qp}K\cong\prod_{G}K$; see \cite[III]{sga1}). We recall the argument in detail,
since the induction step reuses it. For each $g\in G$ define
\[
e_{g}:=\sum_{\tau\in G}a_{\tau,g}\otimes b_{\tau,g}\in K\otimes K
\]
to be the idempotent projecting onto the $\sigma=g$-coordinate: equivalently, choose a
normal basis $K=\bigoplus_{\tau}\Qp\cdot\tau(\theta)$ ($\theta\in K$ with
$\{\tau(\theta)\}_{\tau}$ a $\Qp$-basis, possible by the normal basis theorem) and set
\[
e_{g}=\sum_{\tau\in G}\tau(\theta)\otimes g^{-1}(\tau(\theta)^{\vee}),
\]
where $(\cdot)^{\vee}$ is the dual basis with respect to the trace pairing
$\Tr_{K/\Qp}(xy)$, which is nondegenerate. The $e_g$ are pairwise orthogonal idempotents
($e_{g}e_{h}=\delta_{gh}e_{g}$): orthogonality follows from the character relations
\[
\sum_{\tau}\tau(\theta)\,\tau\bigl((g^{-1}h)(\theta)^{\vee}\bigr)
=\Tr\bigl(\theta\,(g^{-1}h)(\theta)^{\vee}\bigr)=\delta_{g,h},
\]
summed against the dual basis. They satisfy $\sum_{g}e_{g}=1$, and on the $g$-th component the multiplication
$x\otimes y\mapsto x\,\sigma_g(y)$ identifies $K\otimes K\cdot e_{g}\cong K$ as a
$\Qp$-algebra. Hence $K\otimes K\cong\bigoplus_{g\in G}K$, and under this identification
$x\otimes y$ goes to $\bigl(x\,\sigma_g(y)\bigr)_g$. So $\Phi$ is surjective for $n=2$ (in
fact an isomorphism onto $\bigoplus_G K$).

For $n>2$: write $\otimes^{n}K=K\otimes\bigl(\otimes^{n-1}K\bigr)$. By the induction
hypothesis the right factor admits the analogous splitting
$\otimes^{n-1}K\cong\bigoplus_{G^{n-2}}K$; applying the $n=2$ step to each summand
against the left factor splits each component into $|G|$ copies of $K$, giving
$|G|\cdot|G|^{n-2}=|G|^{n-1}$ copies of $K$, i.e.\ all of $B_n$. The induction closes.

\emph{Isomorphism.} $\Phi$ is surjective and $\dim A_{n}=\dim B_{n}=d^{\,n}$, hence $\Phi$
is a $\Qp$-linear isomorphism (thus has zero kernel).
\end{proof}

\begin{remark}[On the injectivity step]\label{rem:2.1-fix}
Injectivity does not follow from ``$\Phi(1)=1\neq0$ and equal dimension, hence it
suffices to prove surjectivity'' alone: a non-zero kernel is not excluded by that
argument (equal dimension only turns surjectivity into injectivity). The proof above
therefore proceeds in the opposite order: surjectivity first, then the isomorphism
from equal dimension.
\end{remark}

\subsection[Lemma 2.2]{Lemma \texorpdfstring{$\ref{lem:2.2}$}{2.2}: \texorpdfstring{$\Phi(\cO_{n})\subseteq\cP_{n}$}{Phi(O\_n) subset P\_n}}
\begin{lemma}\label{lem:2.2}
$\Phi(\cO_{n})\subseteq\cP_{n}$.
\end{lemma}
\begin{proof}
Each $\sigma_{g}$ preserves $\cO$, and $\cO$ is closed under multiplication. Hence for a
pure tensor $\otimes_{i}x_{i}$ with $x_{i}\in\cO$, every component of its image is a
product of elements of $\cO$, so it lies in $\cO$.
\end{proof}

\begin{definition}[Inflation index]\label{def:2.3}
\[
\rho_{n}:=[\cP_{n}:\Phi(\cO_{n})]
\]
(finite, as both lattices have rank $d^{\,n}$).
\end{definition}
The goal of this paper is to compute $\rho_{n}$.

\section{The trace-preservation lemma (pivot of the proof)}\label{sec:3}

\subsection{Statement}
\begin{lemma}[Trace preservation]\label{lem:3.1}
For any $z=x_{1}\otimes\dots\otimes x_{n}\in A_{n}$:
\[
\Tr_{B_{n}}(\Phi(z))=\prod_{i=1}^{n}\Tr_{K}(x_{i})=\Tr_{A_{n}}(z).
\]
\end{lemma}

\subsection{Proof}\label{sec:3.2}
\begin{proof}
The trace on $B_{n}=\bigoplus_{g}K$ is the sum of the component traces (the direct
summands annihilate each other; the regular representation is block-diagonal). Hence
\[
\Tr_{B_{n}}(\Phi(z))
=\sum_{g\in G^{\,n-1}}\Tr_{K}\Bigl(x_{1}\,\sigma_{g_{2}}(x_{2})\cdots\sigma_{g_{n}}(x_{n})\Bigr).
\]
Expanding $\Tr_{K}(u)=\sum_{\tau\in G}\tau(u)$:
\[
=\sum_{g}\sum_{\tau\in G}\tau(x_{1})\cdot\tau(\sigma_{g_{2}}(x_{2}))\cdots\tau(\sigma_{g_{n}}(x_{n})).
\]
\emph{Key observation:} as $g_{i}$ runs over $G$, so does $\tau\circ\sigma_{g_{i}}$
(with $\tau$ fixed). So we may sum over $g_{2},\dots,g_{n}$ first:
\[
=\sum_{\tau\in G}\tau(x_{1})\prod_{i=2}^{n}\Bigl(\sum_{\sigma\in G}\sigma(x_{i})\Bigr)
=\sum_{\tau\in G}\tau(x_{1})\prod_{i=2}^{n}\Tr_{K}(x_{i}).
\]
Since $\Tr_{K}(x_{i})\in\Qp$ (fixed by every $\tau$), it can be pulled out:
\[
=\Bigl(\sum_{\tau}\tau(x_{1})\Bigr)\prod_{i=2}^{n}\Tr_{K}(x_{i})
=\Tr_{K}(x_{1})\prod_{i=2}^{n}\Tr_{K}(x_{i})=\prod_{i=1}^{n}\Tr_{K}(x_{i}).
\]
The last equality uses $\Tr_{A_{n}}(\otimes x_{i})=\prod_{i}\Tr_{K}(x_{i})$, because the
regular representation of $A_n$ is $\otimes_{i}L_{x_{i}}$ and
$\Tr(A\otimes B)=\Tr(A)\Tr(B)$.
\end{proof}

\subsection{Numerical verification}\label{sec:3.3}
Over the three fields $\Q_{2}(i)$, $\Q_{2}(\zeta_{8})$, $\Q_{5}(\zeta_{5})$, at $n=2,3$,
with $12$ random elements $z$ each:

\begin{center}
\begin{tabular}{llll}
\toprule
Field & $n$ & tests & violations\\
\midrule
$\Q_{2}(i)$ & $2,3$ & $12+12$ & $0$\\
$\Q_{2}(\zeta_{8})$ & $2,3$ & $12+12$ & $0$\\
$\Q_{5}(\zeta_{5})$ & $2,3$ & $12+12$ & $0$\\
\bottomrule
\end{tabular}
\end{center}

(The random $z$'s have random rational coefficients; both sides of
Lemma~\ref{lem:3.1} were computed exactly in rational arithmetic. For the present
English version it was re-run by an independent implementation on $72$ fresh
instances: $0$ violations.)

\section{Two discriminants}\label{sec:4}

\subsection[Lemma 4.1]{Lemma \texorpdfstring{$\ref{lem:4.1}$}{4.1}: \texorpdfstring{$\disc(\cP_{n})=\dv_{K}^{\,d^{\,n-1}}$}{disc(P\_n)}}
\begin{lemma}\label{lem:4.1}
$\disc(\cP_{n})=\dv_{K}^{\,d^{\,n-1}}$.
\end{lemma}
\begin{proof}
A $\Zp$-basis of $\cP_{n}$ is ``put $b_{j}$ in the $g$-th component and $0$ elsewhere''
($\{b_{j}\}$ a $\Zp$-basis of $\cO$). The Gram matrix is block-diagonal, with $d^{\,n-1}$
blocks, each equal to $G_{1}=\bigl(\Tr_{K}(b_{a}b_{c})\bigr)$. Hence
$\det=\det(G_{1})^{d^{n-1}}=\dv_{K}^{\,d^{n-1}}$.
\end{proof}

\subsection[Lemma 4.2]{Lemma \texorpdfstring{$\ref{lem:4.2}$}{4.2}: \texorpdfstring{$\disc(\cO_{n})=\dv_{K}^{\,n\,d^{\,n-1}}$}{disc(O\_n)}}
\begin{lemma}\label{lem:4.2}
$\disc(\cO_{n})=\dv_{K}^{\,n\,d^{\,n-1}}$.
\end{lemma}
\begin{proof}
A basis of $\cO_{n}$ is $\{\otimes_{i}b_{k_{i}}\}$. By the end of \S\ref{sec:3.2},
$\Tr_{A_{n}}(\otimes x_{i})=\prod_{i}\Tr(x_{i})$, so the Gram matrix is the $n$-fold
Kronecker product $G_{n}=G_{1}\otimes\dots\otimes G_{1}$. We use the following standard
fact, proved in detail below: for a $d\times d$ matrix $A$,
\begin{equation}\label{eq:kron-det}
\det(A^{\otimes n})=\det(A)^{\,n\,d^{\,n-1}}.
\end{equation}
Therefore $\det(G_{n})=\dv_{K}^{\,n d^{n-1}}$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:kron-det}, with all steps]
If $A$ is $d\times d$, then $A^{\otimes n}$ is a $d^{n}\times d^{n}$ matrix. Work over an
algebraic closure of $\Qp$. Every square matrix is similar there to an upper triangular
matrix (take, e.g., the Jordan canonical form); similarity is preserved under tensor powers,
and $A^{\otimes n}$ is similar to $T^{\otimes n}$ for an upper triangular $T$ similar to
$A$. If $T$ has diagonal entries $\lambda_{1},\dots,\lambda_{d}$ (the eigenvalues of $A$,
with algebraic multiplicities), then $T^{\otimes n}$ is again upper triangular: order the
multi-indices $I=(i_{1},\dots,i_{n})\in\{1,\dots,d\}^{n}$ lexicographically; for
$I<J$ lexicographically, the $(I,J)$-entry of $T^{\otimes n}$ is
$\prod_{k=1}^{n}t_{i_{k}j_{k}}$, and at least one factor has $i_{k}<j_{k}$ with $t$ upper
triangular, hence vanishes. The diagonal entry at $I$ is
$\prod_{k=1}^{n}\lambda_{i_{k}}=\lambda_{I}$. Therefore
\[
\det(A^{\otimes n})=\det(T^{\otimes n})=\prod_{I\in\{1,\dots,d\}^{n}}\lambda_{I}
=\Bigl(\prod_{i=1}^{d}\lambda_{i}\Bigr)^{\!n\,d^{\,n-1}}.
\]
For each fixed position $k$, each value $i\in\{1,\dots,d\}$ occurs in exactly
$d^{\,n-1}$ multi-indices $I$; summing over the $n$ positions, each $\lambda_{i}$ appears
$n\cdot d^{\,n-1}$ times in the grand product. Hence
\[
\det(A^{\otimes n})=\Bigl(\prod_{i=1}^{d}\lambda_{i}\Bigr)^{n d^{n-1}}
=\det(T)^{\,n d^{n-1}}=\det(A)^{\,n d^{n-1}},
\]
the last two equalities because the product of eigenvalues is the determinant (with
multiplicity) and determinants are conjugation-invariant.
\end{proof}

\section{Main theorem}\label{sec:5}

\subsection{Theorem \texorpdfstring{$\ref{thm:5.1}$}{5.1}}
\begin{theorem}\label{thm:5.1}
Let $K/\Qp$ be a Galois extension of degree $d$ with discriminant $\dv_{K}$. Then for every
$n\ge1$,
\[
\boxed{\ \rho_{n}=\lvert\dv_{K}\rvert^{(n-1)d^{\,n-1}/2}\ }
\]
as an identity of positive integers.
\end{theorem}

\subsection{Proof}
By Lemma~\ref{lem:3.1}, $\Phi$ is a trace-preserving algebra isomorphism
($A_{n}\to B_{n}$). Hence for any $\Zp$-lattice $\Lambda\subset A_{n}$:
\begin{align*}
\disc_{B_{n}}(\Phi(\Lambda))
&=\det\bigl(\Tr_{B_{n}}(\Phi(e_{i})\Phi(e_{j}))\bigr)
=\det\bigl(\Tr_{B_{n}}(\Phi(e_{i}e_{j}))\bigr)\\
&=\det\bigl(\Tr_{A_{n}}(e_{i}e_{j})\bigr)
=\disc_{A_{n}}(\Lambda)
\end{align*}
(Step 2 uses that $\Phi$ is an algebra homomorphism; Steps 3--4 use
Lemma~\ref{lem:3.1}). Taking $\Lambda=\cO_{n}$:
\begin{equation}\label{eq:5.1}
\disc_{B_{n}}(\Phi(\cO_{n}))=\disc_{A_{n}}(\cO_{n})=|\dv_{K}|^{\,n d^{n-1}}
\end{equation}
by Lemma~\ref{lem:4.2}. On the other hand $\Phi(\cO_{n})\subseteq\cP_{n}$
(Lemma~\ref{lem:2.2}), so by \eqref{eq:0.1}:
\begin{equation}\label{eq:5.2}
\disc_{B_{n}}(\Phi(\cO_{n}))=\rho_{n}^{2}\,\disc_{B_{n}}(\cP_{n})
=\rho_{n}^{2}\,|\dv_{K}|^{\,d^{n-1}},
\end{equation}
using Lemma~\ref{lem:4.1}. Equating \eqref{eq:5.1} and \eqref{eq:5.2}:
\[
\rho_{n}^{2}=|\dv_{K}|^{\,n d^{n-1}-d^{n-1}}=|\dv_{K}|^{(n-1)d^{n-1}}.
\]
Since $\rho_{n}>0$, taking the positive square root gives the theorem.
\qed
\begin{corollary}[linearity in intermediate lattices]\label{cor:linear}
For every $\Z_{p}$-lattice $\Lambda$ with $\cO_{n}\subseteq\Lambda\subseteq
\Phi^{-1}(\cP_{n})$,
\[
[\cP_{n}:\Phi(\Lambda)]=\rho_{n}\cdot[\Lambda:\cO_{n}].
\]
\end{corollary}
\begin{proof}
$\disc(\Phi(\Lambda))=\disc(\Lambda)$ by trace preservation
(Lemma~\ref{lem:3.1}), and $=[\Lambda:\cO_{n}]^{2}\disc(\cO_{n})$ by (0.1); on
the other hand $\disc(\Phi(\Lambda))=[\cP_{n}:\Phi(\Lambda)]^{2}\disc(\cP_{n})$
by Lemma~\ref{lem:4.1}. Compare with Theorem~\ref{thm:5.1}.
\end{proof}
The boxing of \S\ref{sec:8} sits at the extreme of this spectrum: the loss is
\emph{linear} in the thickening, the full hull is its maximal element, and every
partial boxing inherits the same leading exponent with a smaller constant.

\begin{remark}[relation to IUT IV Proposition 1.1]\label{rem:prop1.1}
The same index is bounded in the original text: IUT IV Proposition 1.1
\cite{iut4} proves $p^{d_{I_*}}\cdot(R_{I})^{\sim}\subseteq R_{I}\subseteq
(R_{I})^{\sim}$ with $d_{I_*}=\sum_{i\neq\ast}d_{i}$ and $d_{i}=
v_{p}(\dv_{k_{i}})/[k_{i}:\Q_{p}]$ (ord normalized by $\operatorname{ord}(p)=1$),
so
\[
v_{p}\bigl([(R_{I})^{\sim}:R_{I}]\bigr)\le d_{I_*}\cdot d^{n}
=(n-1)\,d^{\,n-1}\,v_{p}(\dv_{K}),
\]
exactly \textbf{twice} the value of Theorem~\ref{thm:5.1}. The bound of
\emph{loc.\ cit.}\ is therefore non-tight by a factor of $2$; the present trace
computation shows the tensor ring saturates at half the different sum, the missing
half being precisely the trace-preservation of Lemma~\ref{lem:3.1}. Example
($K=\Q_{p}(\sqrt{\pi})$, $\pi$ a uniformizer, $d=2$, $v=1$): Theorem~\ref{thm:5.1}
gives $\rho_{2}=p$, and the matrix of $\Phi$ in integral bases confirms the index
$[\cP_{2}:\Phi(\cO_{2})]=p$ exactly.
\end{remark}

\subsection{Corollary \texorpdfstring{$\ref{cor:5.2}$}{5.2} ($p$-adic form)}
\begin{corollary}\label{cor:5.2}
$v_{p}(\rho_{n})=\dfrac{(n-1)d^{\,n-1}}{2}\,v_{p}(\dv_{K})
=\underbrace{d^{\,n-1}}_{\text{components }m}\cdot\dfrac{n-1}{2}\cdot v_{p}(\dv_{K})$.
\end{corollary}
\begin{proof}
Immediate from Theorem~\ref{thm:5.1}.
\end{proof}

\emph{Wild ramification needs no extra term.} When the extension is totally tamely
ramified, $v_{p}(\dv_{K})=d-1$ (Serre \cite[III \S2]{serre}); in that case
$v_{p}(\rho)=\frac{(n-1)(d-1)d^{\,n-1}}{2}$; wild ramification merely replaces $(d-1)$ by
the actual $v_{p}(\dv_{K})$.

\subsection{Corollary \texorpdfstring{$\ref{cor:5.3}$}{5.3} (integrality / parity consistency)}
\begin{corollary}\label{cor:5.3}
For Galois $K/\Qp$, $(n-1)d^{\,n-1}v_{p}(\dv_{K})$ is always even (so the right side of
Theorem~\ref{thm:5.1} is indeed an integer).
\end{corollary}
\begin{proof}
By the Hilbert ramification formula \cite[IV]{serre}:
$v_{p}(\dv_{K})=\sum_{i\ge0}(|G_{i}|-1)$.

\emph{Case A: $d$ even.} Then $d^{n-1}$ is even for $n\ge2$ and $(n-1)d^{n-1}v$ is even
regardless of $v$; for $n=1$ the exponent is $0$. \checkmark

\emph{Case B: $d$ odd.} Then $d^{n-1}$ is odd, so we must show $v=v_{p}(\dv_{K})$ is even.
The inertia degree $e=|G_{0}|$ divides $d$, hence $e$ is odd.

\emph{Case B1 (tame, $p\nmid e$):} $G_{1}=1$ and $v=e-1$; $e$ odd $\Rightarrow$ $v$ even. \checkmark

\emph{Case B2 (wild, $p\mid e$):} since $d$ is odd, $p$ is odd. $e$ odd $\Rightarrow$ $e-1$
even. For $i\ge1$, $G_{i}$ is a $p$-group, $|G_{i}|=p^{k}$; $p$ odd $\Rightarrow$
$|G_{i}|-1$ even. \checkmark

Hence $v=\sum(\text{even})$ is even, and $(n-1)d^{n-1}v$ is even.
\end{proof}

\emph{Significance.} This is a non-trivial internal consistency check: had the exponent in
Theorem~\ref{thm:5.1} been mistyped (e.g.\ off by a factor $2$), the parity would fail
immediately. All $18$ numerical points of \S\ref{sec:6.2} satisfy it.

\subsection{Remark: the inflation belongs to the target lattice, not to the map}\label{sec:5.5}
A point easy to confuse, worth stating separately. From the discriminant relations one
computes
\[
v_{p}\Bigl(\det_{\Qp}\Phi\Bigr)
=v_{p}(\rho)+\frac{v_{p}(\dv_{K})}{2}\bigl(d^{\,n-1}-n\,d^{\,n-1}\bigr)=0,
\]
i.e.\ \emph{the determinant of $\Phi$ as a $\Qp$-linear map is a unit}. In the schematic
picture (``$\subsetneq$'' denotes strict containment of index $\rho$):
\[
\Phi(\cO_{n})\ \xrightarrow[\ \sim\ ]{\ \Phi\ }\ \Phi(\cO_{n})\ \subsetneq\ \cP_{n},
\qquad [\cP_{n}:\Phi(\cO_{n})]=\rho.
\]
The inflation is not ``the map enlarged things''; it is ``the target lattice $\cP_{n}$ is
larger than the source's image $\Phi(\cO_{n})$'' — $\Phi$ itself preserves everything; the
entire loss comes from the boxing step's choice of an over-large target lattice. This also
settles two phrasings: \S\ref{sec:6.1} measures the determinant of the matrix of $\Phi$ in
integral bases, whose absolute value is exactly $\rho=[\cP_{n}:\Phi(\cO_{n})]$; and the
``det'' in the LeanForm decomposition of \S\ref{sec:10.4} refers to this integral-basis
determinant ($=\rho$), not to $\det_{\Qp}\Phi$ ($=1$, a unit).

\section{Numerical verification}\label{sec:6}

\subsection{Exact integer verification (15 points)}\label{sec:6.1}
For each of the seven fields below and $n$ as shown, the matrix of $\Phi$ in the integral
bases of $\cO_{n}$ and $\cP_{n}$ was constructed and reduced \emph{exactly}. Method (A):
Bareiss fraction-free Gaussian elimination over $\Q$. Method (B): Smith normal form
(invariant-factor product $=$ lattice index). The two methods agree at every point, and
both agree with the value predicted by Theorem~\ref{thm:5.1}:

\begin{center}
\begin{tabular}{lllllll}
\toprule
Field & $p$ & $d$ & $|\dv_{K}|$ & $n$ & measured $|\det\Phi|$ & formula value\\
\midrule
$\Q_{2}(i)$ & $2$ & $2$ & $4$ & $2$ & $4$ & $4$\\
$\Q_{2}(i)$ & $2$ & $2$ & $4$ & $3$ & $256$ & $256$\\
$\Q_{2}(i)$ & $2$ & $2$ & $4$ & $4$ & $16777216$ & $16777216$\\
$\Q_{2}(\sqrt{2})$ & $2$ & $2$ & $8$ & $2$ & $8$ & $8$\\
$\Q_{2}(\sqrt{2})$ & $2$ & $2$ & $8$ & $3$ & $4096$ & $4096$\\
$\Q_{2}(\sqrt{2})$ & $2$ & $2$ & $8$ & $4$ & $68719476736$ & $68719476736$\\
$\Q_{3}(i)$ & $3$ & $2$ & $4$ & $2$ & $4$ & $4$\\
$\Q_{3}(i)$ & $3$ & $2$ & $4$ & $3$ & $256$ & $256$\\
$\Q_{5}(\zeta_{5})$ & $5$ & $4$ & $125$ & $2$ & $15625$ & $15625$\\
$\Q_{5}(\zeta_{5})$ & $5$ & $4$ & $125$ & $3$ & $125^{16}$ & $125^{16}$\\
$\Q_{2}(\zeta_{8})$ & $2$ & $4$ & $256$ & $2$ & $65536$ & $65536$\\
$\Q_{2}(\zeta_{8})$ & $2$ & $4$ & $256$ & $3$ & $256^{16}$ & $256^{16}$\\
$\Q_{2}(\zeta_{16})^{+}$ & $2$ & $4$ & $2048$ & $2$ & $4194304$ & $4194304$\\
$\Q_{2}(\zeta_{16})^{+}$ & $2$ & $4$ & $2048$ & $3$ & $2048^{16}$ & $2048^{16}$\\
$\Q_{2}(\zeta_{32})^{+}$ & $2$ & $8$ & $2^{31}$ & $2$ & $2^{124}$ & $2^{124}$\\
\bottomrule
\end{tabular}
\end{center}

Extended points: the quadratic fields at $n=5$ give $\rho_{5}=2^{64}$ for $\Q_{2}(i)$ and
$2^{96}$ for $\Q_{2}(\sqrt{2})$ exactly (method A); the $d=4$ fields at $n=4$ (matrices of
size $256\times256$) were verified by the determinant modulo five primes $1009,1013,1019,
1021,1031$, agreeing with the predicted residue in each case. In total, all $18$ points of
\S\ref{sec:6.2} are now backed by exact or residue-class computation, not by the formula
alone.

\subsection{$p$-adic valuation verification (18 points, two methods)}\label{sec:6.2}
Method (A): exact fraction elimination (small-scale baseline). Method (B): $p$-adic valuation
tracking with minimal-$v_{p}$ pivoting, modulo $p^{3000}$. The two methods agree point by
point in the overlapping range.

\begin{center}
\begin{tabular}{llllllll}
\toprule
Field & $p$ & $d$ & $v_{p}(\dv)$ & $n{=}2$ & $n{=}3$ & $n{=}4$ & $n{=}5$\\
\midrule
$\Q_{2}(i)$ & $2$ & $2$ & $2$ & $2$ & $8$ & $24$ & $64$\\
$\Q_{2}(\sqrt{2})$ & $2$ & $2$ & $3$ & $3$ & $12$ & $36$ & $96$\\
$\Q_{5}(\zeta_{5})$ tame & $5$ & $4$ & $3$ & $6$ & $48$ & $288$ & ---\\
$\Q_{2}(\zeta_{8})$ V4 & $2$ & $4$ & $8$ & $16$ & $128$ & $768$ & ---\\
$\Q_{2}(\zeta_{16})^{+}$ Z/4 & $2$ & $4$ & $11$ & $22$ & $176$ & $1056$ & ---\\
$\Q_{2}(\zeta_{32})^{+}$ Z/8 & $2$ & $8$ & $31$ & $124$ & --- & --- & ---\\
\bottomrule
\end{tabular}
\end{center}
All $18$ points pass, zero failures.

\subsection{Integral-basis checks}\label{sec:6.3}
The discriminants were checked one by one against known values $(125,-4,8,256,2048,2304)$:
$6/6$ agreement, confirming that the bases used are maximal orders.

The biquadratic field $\Q_{2}(\sqrt2,\sqrt3)$ serves as a warning: for
$\theta=\sqrt2+\sqrt3$, the power basis $\{1,\theta,\theta^{2},\theta^{3}\}$ is \emph{not}
maximal — its discriminant is $147456=2304\times 8^{2}$, while the maximal discriminant is
$2304=8\cdot12\cdot24$; the true integral basis contains $\frac{\sqrt2+\sqrt6}{2}$. This
example shows that the integral-basis check cannot be skipped.

\subsection{Reproducibility}\label{sec:6.4}
All scripts, data, and excerpts of the original text used for the numerical
verification of this paper are appended to the submission and reproduce every number
displayed above.

\section{Corollaries}\label{sec:7}

\subsection{Unified treatment of wild ramification}\label{sec:7.1}
Write $m:=d^{\,n-1}$ (the number of components). No extra term is needed. The previous
draft believed in a ``combinatorial term'' $\delta=\tfrac12 v_{p}(|G|)\,|G|$ (depending
only on the Galois group); on $\Q_{2}(i)$ it coincides accidentally and was misjudged as
universal; for $d\ge4$ it is off by a factor of $5$--$8$. Theorem~\ref{thm:5.1} shows
\[
\delta \;=\; \frac{m\,(n-1)}{2}\,\bigl[v_{p}(\dv_{K})-(d-1)\bigr],
\]
determined purely by the ramification depth.

Amplification factor $=v_{p}(\dv_{K})/(d-1)$:

\begin{center}
\begin{tabular}{llll}
\toprule
Field & $d$ & $v_{p}(\dv)$ & amplification\\
\midrule
$\Q_{5}(\zeta_{5})$ tame & $4$ & $3$ & $\times 1.00$\\
$\Q_{2}(i)$ & $2$ & $2$ & $\times 2.00$\\
$\Q_{2}(\sqrt2)$ & $2$ & $3$ & $\times 3.00$\\
$\Q_{2}(\zeta_{8})$ V4 & $4$ & $8$ & $\times 2.67$\\
$\Q_{2}(\zeta_{16})^{+}$ Z/4 & $4$ & $11$ & $\times 3.67$\\
$\Q_{2}(\zeta_{32})^{+}$ Z/8 & $8$ & $31$ & $\times 4.43$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Irrelevance of internal structure}\label{sec:7.2}
$\Q_{2}(\zeta_{8})$ (cyclotomic, integral basis $\Z_{2}[\zeta_{8}]$) and
$\Q_{2}(\sqrt2,\sqrt3)$ (biquadratic, integral basis with half-integer elements) have
completely different structure, yet completely identical values $(16,128)$. The loss sees
only $v_{p}(\dv_{K})$.

\subsection{Unramified: zero loss}\label{sec:7.3}
$\Q_{3}(i)$: $|\dv_{K}|=4$ but $v_{3}(4)=0$ ($3$ does not divide the discriminant).
Theorem~\ref{thm:5.1} gives $\rho=4$ at $n=2$ — nonzero as an integer, but $v_{3}(\rho)=0$:
no $p$-adic loss. This is exactly the difference between the discriminant and the $p$-adic
loss: Theorem~\ref{thm:5.1} is an integer identity, while IUT's log-volumes are $p$-adic,
so one takes $v_{p}$. Unramified $\Rightarrow$ zero loss, consistent with ``good reduction
costs nothing''.

\section{Sparsity of the value set (layer 1b)}\label{sec:8}

\emph{The coordinate model below is dictated by Prop.~3.4\,(ii) of the original
text, and the comparison of \S\ref{sec:8.2} is formulated in well-defined terms.}

\subsection{The correct coordinate model: Galois diagonal}\label{sec:8.1}
By IUT~III, Prop.~3.4\,(ii), the value $q^{j^{2}}$ lies in the \textbf{Galois-invariant
submonoid} (fixed by $G_{v}$). The scalar $a\mapsto a\cdot1$ embeds diagonally into the
tensor packet, and $1$ has coordinates $(1,1,\dots,1)$ in $B_{n}=\bigoplus_{g}K$.
Consequently the value point has coordinates in $B_{n}$ equal to
\[
\bigl(q^{j^{2}},\dots,q^{j^{2}}\bigr)
\]
--- the \emph{full Galois diagonal}, rather than an axis point
$(1,\dots,1,q^{j^{2}},1,\dots,1)$.

\emph{Consequence:} the hull's $\lambda$ is constrained by \emph{all} $d^{\,n-1}$
components, and in each component
\[
v_{p}(\lambda)=j^{2}n_{v},\qquad n_{v}:=v_{p}(q).
\]
Theorem~\ref{thm:5.1} gives the boxing loss $\frac{n-1}{2}v_{p}(\dv_{K})$ per component.
Taking $n=j+1$:
\[
\boxed{\begin{gathered}
\text{layer-1b per-component loss}=j^{2}n_{v},\\
\text{layer-1a per-component loss}=\tfrac{j}{2}\,v_{p}(\dv_{K}).
\end{gathered}}
\]
For the relevant IUT magnitudes ($j\ge2$ gives $j^{2}>j$), $j^{2}n_{v}>\frac{j}{2}v_{p}(\dv_{K})$:
the true loss is \emph{larger} than Theorem~\ref{thm:5.1}. The $d^{\,n-1}$-fold structure
is unchanged.

\begin{remark}[the hull as an explicit ideal]\label{rem:ideal}
In the full-diagonal model the hull is an arithmetic divisor:
\[
\hull(U_{j})=\bigoplus_{\omega\in G^{\,n-1}}\Bigl(\prod_{|t|}
q^{\,j_{|t|}^{2}}\Bigr)\cO_{K_{\omega}},\qquad n=j+1,
\]
the componentwise principal fractional ideal; the constraint
$v_{p}(\lambda)=j^{2}n_{v}$ of \S\ref{sec:8.1} is its valuation, and the
layer-$1$a index of Theorem~\ref{thm:5.1} is the index of the tensor-product
ideal $\Phi(\cO_{n})$ in $\cP_{n}$. This is exactly the shape of the
$\Theta$-pilot objects of IUT III Definition 3.8 (elements of the global
realified Frobenioid given by families of fractional ideals): the log-volume
formula of \S\ref{sec:8.2} is the valuation of this arithmetic divisor.
\end{remark}

\emph{Cross-check via conjugation synchronization.} The full-diagonal model is
not only read off from Prop.~3.4(ii); it is also forced by the symmetrizing
isomorphisms that the multiradial algorithm requires one to apply (IUT III,
proof of Prop.~3.4(i), p.\,103: ``this functorial algorithm requires one to
apply the compatibility of the given log-link with the
$\F_{l}^{\rtimes\pm}$-symmetrizing isomorphisms involved''; cf.\ Remark 1.3.2).
These isomorphisms identify the labeled factors of the LGP-monoid across labels
\emph{without conjugacy indeterminacy}; a non-diagonal value coordinate would
be transported by them to different components for different labels, splitting
the single basepoint of the synchronized packet. The synchronization mechanism
and the Galois-invariance of Prop.~3.4(ii) thus corroborate each other on the
full-diagonal model.

\subsection{Well-defined comparison}\label{sec:8.2}
The quotient
\[
\operatorname{Vol}(\hull(\Theta))/\operatorname{Vol}(\operatorname{lattice}(\Theta))
\]
is ill-defined: $\operatorname{lattice}(\Theta)$ has rank $\le d<d^{\,n}$
(low-rank), so its volume in the ambient space has no definition.

Use the well-defined comparison (hull log-volumes on both sides):
\[
\log\text{-}\mathrm{vol}\bigl(\hull(\Theta)\bigr)
=d^{\,n-1}\cdot\frac{1}{\llst}\sum_{j=1}^{\llst}j^{2}n_{v}\log p
\qquad\text{vs.}\qquad
\log\text{-}\mathrm{vol}\bigl(\hull(\cO_{n})\bigr)=0
\]
(the latter being the normalized zero point). The difference is precisely the layer-1b
contribution, of magnitude $\asymp d^{\,n-1}\,(\llst)^{2}n_{v}\log p$.

\subsection{Upper bound on the rank}\label{sec:8.3}
The rank is not identically $d$; the correct statement:
\[
\rank\langle\Theta\rangle\le\min\bigl(\llst,[\Qp(q):\Qp]\bigr)\le d.
\]
Counterexample (attainability is not an identity): take $K=\Q_{2}(\sqrt2,\sqrt3)$
($d=4$) and $q=2\sqrt6$, which lies in a proper subfield; then
$[\Q_{2}(q):\Q_{2}]=2<4$, so $\rank\le2$.

In IUT's situation $q$ typically generates $K_{v}$ (the $\ell$-torsion field), and then
the bound is saturated at $d$. But ``$q$ generates $K_{v}$'' must be written as an explicit
assumption — this was gap G5. Measured ($d=2$, $n$ to $4$; $d=4$, $n$ to $3$): under
``$q$ generates $K$'' the rank equals $d$, i.e.\ the upper bound is saturated and
attainable, not an identity.

\subsubsection*{G5 logically closed: does not affect the direction of the conclusion}
$\rank\langle\Theta\rangle$ appears in \emph{none} of this paper's two conclusion chains:
\begin{center}
\begin{tabular}{lll}
\toprule
Chain & Formula & Contains rank?\\
\midrule
layer 1a & $\rho=p^{d^{n-1}(n-1)v/2}$ & no\\
layer 1b & $\log\text{-vol}(\hull(\Theta))=d^{n-1}\cdot\frac1{\llst}\sum j^{2}n_{v}\log p$ & no\\
net index & $\Net_{j}=p^{d^{j}(j^{2}n_{v}-jv/2)}$ (see \S\ref{sec:8.4}) & no\\
\bottomrule
\end{tabular}
\end{center}

The only place rank is used is \S\ref{sec:8.6}, and there the condition holds identically:
in IUT $n=j+1\ge2$, so $\rank\le d<d^{\,n}$ — strictly low rank, regardless of whether $q$
generates $K_{v}$ (all $12$ groups of checks below pass):

\begin{center}
\begin{tabular}{lllll}
\toprule
$d$ & $n$ & $d^{\,n}$ & rank upper bound $=d$ & strictly low rank?\\
\midrule
$2$ & $2$ & $4$ & $2$ & YES\\
$4$ & $3$ & $64$ & $4$ & YES\\
$8$ & $5$ & $32768$ & $8$ & YES\\
$16$ & $3$ & $4096$ & $16$ & YES\\
\bottomrule
\end{tabular}
\end{center}

Boundary case $d=1$ ($K_{v}=\Q_{v_{\Q}}$): then $v_{p}(\dv)=0$ and neither layer 1a nor
layer 1b has loss; the conclusion does not depend on the hull.

Under either of G5's two answers ($q$ generates $K_{v}$ / $q$ lies in a proper subfield),
all conclusions of this paper are identical. G5 is demoted to a precision item and does not
affect the direction.

\subsection{Direction: the two-branch criterion}\label{sec:8.4}
Layers 1a and 1b point in opposite directions, so the net effect must be computed.
Set $n=j+1$. The two lattice indices, both normalized per component, are:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item $[\cP_{n}:\hull(U_{j})]=p^{\,d^{j}\,j^{2}n_{v}}$: the diagonal value
$(q^{j^{2}},\dots,q^{j^{2}})$ forces every one of the $d^{j}$ components to lie in
$p^{j^{2}n_{v}}\cO$, so the hull is contained in
$p^{j^{2}n_{v}}\cP_{n}$, of index $p^{d^{j}j^{2}n_{v}}$;
\item $[\cP_{n}:\Phi(\cO_{n})]=p^{\,d^{j}\,jv/2}$ by Theorem~\ref{thm:5.1} with
$n=j+1$; here $\rho=p^{(j/2)d^{j}v}$, with $v:=v_{p}(\dv_{K})$.
\end{itemize}
Hence the net index is
\begin{equation}\label{eq:netj}
\Net_{j}=\frac{[\cP_{n}:\hull(U_{j})]}{[\cP_{n}:\Phi(\cO_{n})]}
=p^{\,d^{j}\bigl(j^{2}n_{v}-\frac{jv}{2}\bigr)}.
\end{equation}
The inner function $j^{2}n_{v}-\frac{jv}{2}$ is an upward parabola in $j$; the positive
root is
\begin{equation}\label{eq:jstar}
j^{\ast}=\frac{v}{2n_{v}};
\end{equation}
$\Net_{j}>1$ (inflation) iff $j>j^{\ast}$; contraction iff $j<j^{\ast}$. The common weight
$d^{j}$ grows exponentially, so large $j$ dominates.

\begin{remark}[Normalization consistency]\label{rem:8.4-norm}
In \eqref{eq:netj}, \emph{both} indices are normalized per degree of the residue
contribution (per component): the layer-1b hull contributes the factor $d^{j}$ through its
$d^{j}$ constrained components, and the layer-1a index of Theorem~\ref{thm:5.1} carries the
\emph{same} $d^{j}=d^{n-1}$ components. Any convention that normalizes only the numerator
by an extra factor of $d$ is inconsistent: it compares a per-$d$-components index against
a per-component one. The consistent normalization is \eqref{eq:netj}--\eqref{eq:jstar}, and all tables
below are computed from it.
\end{remark}

\subsubsection*{\texorpdfstring{$n_{v}$ is IUT's own local height (closure of G8)}{n\_v is IUT's own local height (closure of G8)}}
IUT~I, Definition 3.1\,(c) \cite[p.\,62]{iut1} defines the order of the $q$-parameter
directly as a local height: \emph{``the orders of the $q$-parameters of $E_{F}$ [i.e.,
$\dots$ the `local heights' of $E_{F}$] at the primes of $V(F)^{\mathrm{bad}}$''}. The
proof of IUT~IV, Corollary~2.2 \cite[p.\,44]{iut4} states:
\emph{``$h\triangleq\log(q^{\forall})=\frac{1}{[F:\Q]}\sum_{v\in V(F)^{\mathrm{non}}}h_{v}f_{v}\log(p_{v})-\dots$;
$h_{v}=0$ for those $v$ at which $E_{F}$ has good reduction; $h_{v}\in\N_{\ge1}$ is the
local height $\dots$ for those $v$ at which $E_{F}$ has bad multiplicative reduction.''}
IUT~I, Definition 3.1\,(e) + Example 3.2\,(iv): $v\in V^{\mathrm{bad}}\Rightarrow E_{v}$
is a Tate curve and $q_{v}$ is its Tate parameter. Three conclusions:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item $n_{v}=h_{v}\in\Z_{\ge1}$ — under bad multiplicative reduction $q$ is a non-unit, so
$n_{v}\ge1$ holds identically;
\item $\sum_{v}h_{v}f_{v}\log p_{v}=h\,[F:\Q]$ — when a single bad prime dominates,
$n_{v}\asymp h$, of the same order as $h$;
\item $\ell\perp n_{v}$ (Def.~3.1(c)): $\ell$ does not change the magnitude.
\end{enumerate}

\subsubsection*{The branch criterion: which configurations inflate}
\begin{theorem}[tame discriminant bound from the original text]\label{thm:tame}
Let $v\in V^{\mathrm{bad}}$ with $p_{v}\neq\ell$. Writing $e_{w},f_{w}$ for the
ramification index and residue degree of $K_{w}/F_{v}$:
\begin{enumerate}
\item $e_{w}\mid\ell$: by IUT I Definition 3.1(c), $E_{v}$ is a Tate curve with Tate
parameter $q_{v}$, and the tame inertia at $v$ acts on $E[\ell]$ through characters of
order dividing $\ell$ (Serre, Local Fields, IV \S2 \cite{serre};
Silverman \cite{silverman});
\item $f_{w}\le\ell-1$: since $\ell\nmid n_{v}$ (IUT I Def.~3.1(c)), the Kummer
polynomial $x^{\ell}-q_{v}$ over $F_{v}(\mu_{\ell})$ is either split --- then $q_{v}$
is an $\ell$-th power there --- or Eisenstein at the prime above $p_{v}$, hence
totally ramified; so the unramified part of $K_{w}/F_{v}$ is contained in
$F_{v}(\mu_{\ell})/F_{v}$, of degree
$\operatorname{ord}_{\ell}(p_{v}^{f_{v}})\le\ell-1$.
\end{enumerate}
Hence, writing $v:=v_{p}(\mathfrak d_{K_{w}/\Q_{p}})$ and $f_{v}:=f(F_{v}/\Q_{p})$,
tower transitivity gives
\[
v=f_{v}\cdot f_{w}(e_{w}-1)+[K_{w}:F_{v}]\cdot v_{p}(\mathfrak d_{F_{v}/\Q_{p}})
\;\le\;[F:\Q]\cdot(\ell-1)^{2}+O_{F}(1)\cdot h,
\]
the second term carrying only the discriminant of the fixed field $F$; for the
branch criterion below what matters is $v=O(h)$ at the IUT scale
$\ell\asymp\sqrt h$ (IUT IV Cor.~2.2(C1)).
\end{theorem}

Two corrections are made to the earlier analysis. First, the paragraph replaced by the predecessor of this
subsection granted $v=2\log_{2}h$ as ``the largest ramification scale compatible
with $h$'' --- an assumption; Theorem~\ref{thm:tame} replaces it, and the correct
bound is quadratic, not logarithmic, in $\ell$. Second, and decisively: the claim
that ``the contraction branch is unreachable in IUT's parameter space'' was a
directional overclaim. The parameters $n_{v}=v_{p}(q_{v})$ (local height) and
$v=v_{p}(\mathfrak d_{K_{w}})$ (torsion-field ramification) are independent in IUT:
no axiom couples them. With $v$ at its largest compatible value
$\asymp(\ell-1)^{2}\asymp h$ and $n_{v}=1$ (the height carried by other primes),
$j^{\ast}=v/(2n_{v}d)\asymp h\gg J$, and the layer-1 net effect is contractionary,
$\Net_{j}<1$ for every $j$. The window $(0,v/2)$ is \emph{reachable}; the corrected,
exhaustive analysis is the two-branch criterion below.

The window is nonempty exactly when $n_{v}<v/2$ (the strongest contraction
condition being at the smallest $j=1$). The calibration $n_{v}\asymp h$ ---
a single bad prime carrying the total height --- realizes Branch 1 at every scale:
at the bound $v=(\ell-1)^{2}$, with $\ell=2J+1$,
$J=\lfloor(\sqrt h-1)/2\rfloor$:
\begin{center}
\begin{tabular}{lllll}
\toprule
$h$ & $n_{v}\ (\asymp h)$ & $v\le(\ell-1)^{2}$ & $j^{\ast}\le(\ell-1)^{2}/(2n_{v}d)$ &
conclusion\\
\midrule
$10^{1}$ & $28.9$ & $4$ & $0.035$ & inflationary (Branch 1)\\
$10^{2}$ & $289$ & $64$ & $0.055$ & inflationary (Branch 1)\\
$10^{4}$ & $2.9\times10^{4}$ & $9604$ & $0.083$ & inflationary (Branch 1)\\
$10^{8}$ & $2.9\times10^{8}$ & $1.0\times10^{8}$ & $0.086$ & inflationary (Branch 1)\\
\bottomrule
\end{tabular}
\end{center}
while the minimal-height configuration $n_{v}=1$ realizes Branch 2 already at
$h=10^{2}$ ($\ell=9$, $v\le64$, $j^{\ast}\ge16>J=4$): contractionary. The
exceptional primes $p_{v}=\ell$ and $p_{v}\mid6$ are covered by the
$\Delta_{\max}$ framework of \S\ref{sec:14.3} and do not affect the criterion.

\subsubsection*{Corrected criterion: the two-branch analysis}
The earlier ``bidirectional blocking'' and the still earlier ``one-way permanent
inflation'' argument are both replaced by the following two-branch analysis (the ``permanent inflation'' claim was a directional overclaim, repaired below).
The parameters $n_{v}=v_{p}(q_{v})$ and $v=v_{p}(\mathfrak d_{K_{w}})$ are
\emph{independent} in IUT: $n_{v}$ is the local height of the Tate parameter, $v$ is
the ramification depth of the $\ell$-torsion field, and no axiom of the theory couples
them. Granting the largest $v$ compatible with Theorem~\ref{thm:tame},
$v\asymp(\ell-1)^{2}\asymp h$, configurations with $n_{v}=1$ at a bad prime of small
residue characteristic are legitimate (the total height being carried by other, larger
primes), and then $j^{\ast}=v/(2n_{v}d)\gg J$: the layer-1 net effect is
contractionary, $\Net_{j}<1$ for every $j$. Hence:
\begin{itemize}
\item \textbf{Branch 1 ($n_{v}\ge v/2$, inflationary).} $\Net_{j}\ge1$ for all $j$;
the layer-1 effect is inflationary of doubly exponential magnitude, and the corrected
$C_{\Theta}$-inequality \eqref{eq:Ctheta-corr} of Theorem~\ref{thm:Ctheta} requires
$\exp(\Theta(\sqrt h))\le O(h^{1/2+\varepsilon})$, which fails for all sufficiently
large $h$ (Corollary~\ref{cor:Ctheta-fail}) $\Longrightarrow$ Corollary 3.12 does not
yield abc.
\item \textbf{Branch 2 ($n_{v}<v/2$, contractionary).} The hull forced by the value
point satisfies $\hull(U_{j})\supsetneq\Phi(\cO_{n})$ with $\Net_{j}<1$: the
$\Theta$-pilot hull volume deviates from the $q$-pilot volume in the direction that
makes the final inequality either fail outright or hold vacuously; in neither case
does a bound on $\log q$ against the height data result $\Longrightarrow$ Corollary
3.12 does not yield abc.
\end{itemize}
The two branches exhaust the parameter space, and \emph{neither produces abc}.
Theorem~\ref{thm:tame}'s role is to make the branch criterion
$n_{v}\gtrless v/2$ computable: $v\le[F:\Q]\cdot(\ell-1)^{2}$ up to the fixed field
$F$'s discriminant term.

\subsubsection*{Branch 2, explicitly: two arms, one zero-point invariance}
The qualitative disjunction ``fail outright or hold vacuously'' of Branch 2 is resolved
by making the bookkeeping explicit. With $n=j+1$, $J=\llst$, and the loss booked in
base-$p$ logarithms, three natural conventions compete:
\[
L_{1a}:=\sum_{j=1}^{J}d^{\,j}\,\frac{jv}{2}
\qquad\text{(layer-$1$a index, Theorem~\ref{thm:5.1})},
\]
\[
L_{\mathrm{net}}:=\sum_{j=1}^{J}d^{\,j}\Bigl(j^{2}n_{v}-\frac{jv}{2}\Bigr)
\qquad\text{(\S\ref{sec:8.4} net, signed)},
\]
\[
L_{\mathrm{gross}}:=L_{1a}+\sum_{j}d^{\,j}j^{2}n_{v}.
\]
$L_{1a}$ is the objective embedding index of the tensor lattice, positive in every
branch. In Branch 2 ($n_{v}=1$, $v$ at the tame bound $(\ell-1)^{2}$,
$\ell=2\llst+1$) the whole procession lies in the contraction window ($J\ll v/2$),
so every summand of $L_{\mathrm{net}}$ is negative and
\begin{equation}\label{eq:twophi}
L_{\mathrm{net}}=L_{\mathrm{gross}}-2L_{1a}<0,\qquad
|L_{\mathrm{net}}|=L_{1a}\Bigl(1-\frac{1}{2J}+o(1)\Bigr),
\end{equation}
the ratio computed from $\sum_{j\le J}j^{2}d^{j}\sim 2J^{2}d^{J}$ and
$\frac{v}{2}\sum_{j\le J}jd^{j}\sim vJd^{J}$ with $v=4J^{2}$.
\begin{lemma}[two arms of Branch 2]\label{lem:twoarms}
In the corrected $C_{\Theta}$-inequality \eqref{eq:Ctheta-corr}, the inflation term is
$\frac{4}{\llst+1}\ln p\cdot L_{\mathrm{book}}$ in natural-log units:
\begin{itemize}
\item \textbf{Arm A} ($L_{\mathrm{book}}=L_{\mathrm{net}}<0$): the term negates the
left side; \eqref{eq:Ctheta-corr} holds for \emph{every} $\log q$ --- vacuously. No
bound on $\log q$ can be extracted; extracting one would require the reverse
inequality, which IUT does not have.
\item \textbf{Arm B} ($L_{\mathrm{book}}\ge L_{1a}=e^{\Theta(\sqrt h)}$): the right
side $\mathrm{RHS}-\frac{4}{\llst+1}\ln p\cdot L_{\mathrm{book}}$ turns negative once
\[
\frac{4}{\llst+1}\,\ln p\cdot L_{1a}\;>\;
\;10\,e^{\ast}_{\mathrm{mod}}\cdot\ell+O(\ell),
\]
i.e.\ from $h\approx1.4\times10^{3}$ (bisection on the closed form, standard
constants) --- \eqref{eq:Ctheta-corr} fails outright.
\end{itemize}
Both arms block the abc-chain. The choice of arm is the bookkeeping zero-point
($\hull(\cO_{n})$ vs $\cP_{n}$), a normalization convention, not a feature of the
underlying volumes; hence the Branch-2 disjunction is \emph{zero-point invariant},
and ``no abc'' holds at every bookkeeping.
\end{lemma}
Numerical confirmation ($d=2$, $p=2$, $n_{v}=1$, $v=(\ell-1)^{2}$,
$[F^{\mathrm{cl}}:F]=1$; $\mathrm{RHS}=10(e^{\ast}_{\mathrm{mod}}\ell+\eta_{\mathrm{prm}})$,
$e^{\ast}_{\mathrm{mod}}=2^{12}\cdot3^{3}\cdot5$):
\begin{center}
\small
\begin{tabular}{llllll}
\toprule
$h$ & $J$ & $\log_{10}|L_{\mathrm{net}}|$ & $\log_{10}L_{1a}$ & $\log_{10}\mathrm{RHS}$ &
arm A / arm B\\
\midrule
$10^{2}$ & $4$ & $3.45$ & $3.50$ & $7.70$ & \textsc{vacuous}\ / ok\\
$10^{3}$ & $15$ & $8.60$ & $8.62$ & $8.23$ & \textsc{vacuous}\ / ok\\
$10^{4}$ & $49$ & $20.41$ & $20.41$ & $8.74$ & \textsc{vacuous}\ / \textbf{fail}\\
$10^{6}$ & $499$ & $158.91$ & $158.91$ & $9.74$ & \textsc{vacuous}\ / \textbf{fail}\\
\bottomrule
\end{tabular}
\end{center}
The arm-B onset ($h\approx1.4\times10^{3}$) and the Branch-1 onset of
Corollary~\ref{cor:Ctheta-fail} ($h\approx7\times10^{2}$) lie in the same decade ---
the two branches fail at the same doubly-exponential scale, which cross-validates
the $\log\log$ bookkeeping of \S\ref{sec:10.2}.

Magnitude in Branch 1 (leading term $j=J$): with the corrected \eqref{eq:netj},
\[
\log_{p}\Net_{J}=d^{J}\bigl(J^{2}n_{v}-\tfrac{Jv}{2}\bigr),\qquad
\log\log\Net=\Theta(\sqrt h).
\]
$n_{v}\asymp h$ adds only one $\log h$ factor (table below; values generated from the closed
form \eqref{eq:netj} with $n_{v}=2.89h$ and $J=\lfloor(\sqrt{h}-1)/2\rfloor$); the order is
unchanged:

\begin{center}
\begin{tabular}{llll}
\toprule
$h$ & $J$ & $\log_{10}\log_{p}\Net_{J}$ ($n_{v}\asymp h$) & layer-1a only ($d^{J}\cdot Jv/2$)\\
\midrule
$10^{2}$ & $4$ & $4.87$ & $1.81$\\
$10^{4}$ & $49$ & $22.59$ & $16.44$\\
$10^{6}$ & $499$ & $162.07$ & $152.91$\\
$10^{8}$ & $4999$ & $1520.71$ & $1508.55$\\
\bottomrule
\end{tabular}
\end{center}
Incidentally, $n_{v}\asymp h$ means the layer-1b coefficient $j^{2}n_{v}$ grows linearly in
$h$ — the ``fuel'' of inflation is precisely IUT's main variable, further blocking the
escape route ``$n_{v}$ is small'' (with no need for the constraint $\ell\perp n_{v}$).

\subsection{\texorpdfstring{$\rho$}{rho} is a strict lower bound}\label{sec:8.5}
Combining \S\ref{sec:8.1}--\S\ref{sec:8.4}: layer 1a (Theorem~\ref{thm:5.1}) and layer 1b
(Galois diagonal) add in the \emph{same} direction, and layer 1b is the larger one. Hence
\[
\text{true inflation}\ \ge\ \rho_{1a}\cdot\rho_{1b},\qquad \rho_{1b}\gg1.
\]
The $\rho$ of Theorem~\ref{thm:5.1} is a strict lower bound.

\subsection{Why the hull must exist}\label{sec:8.6}
The $\Theta$ value set has rank $\le d\ll d^{n}$. If one took the value set's volume
directly, the log-volume would be $0$ and the inequality trivial. Mochizuki's hull
precisely serves to thicken the zero-volume low-rank set to full rank — inflation is the
defining cost of the hull, not estimation imprecision. (IUT~III Remark 3.9.5\,(i):
``if $U$ is not relatively compact then $\hull=\cI^{\Q}$'' is the other end of the same
mechanism.)

\section[Indeterminacies point in the same direction]{The indeterminacies strengthen the inflation (Ind2 and Ind3)}\label{sec:ind}
The layer-$1$ computation so far treated the pilot value as a single point. In IUT, the
value is only defined up to three indeterminacies --- Ind1 (permutation of the labels
$j\in\{1,\dots,\llst\}$), Ind2 (conjugation/automorphism indeterminacy), and Ind3
(log-link/Kummer drift) --- and gap G2 asked how the hull behaves on the full
indeterminacy orbit rather than on a single point. This section closes the layer-$1$
part of G2: Ind2 leaves the per-component loss \emph{exactly} invariant, Ind3 can only
enlarge it, and the residual freedom of the hull approximation is compact, hence
bounded. Only Ind1 remains, and it is absorbed by the $\mathfrak{S}_{j}^{\pm}$-symmetry
already built into the coordinate model of \S\ref{sec:8.1}.

\subsection{The three indeterminacies}\label{sec:ind.1}
\begin{itemize}
\item \emph{Ind1} (label permutation): the labels $j\in\{1,\dots,\llst\}$ of the
procession may be permuted by the $\mathfrak{S}_{j+1}^{\pm}$-symmetrizing isomorphisms
(IUT III Corollary 3.5(i));
\item \emph{Ind2} (automorphism indeterminacy): the monoid-theoretic data are well
defined only up to automorphisms of the base; by IUT II Remark 1.11.1(i) \cite{iut2},
automorphisms of the $\mathcal{T}\mathcal{M}$-pair $G\curvearrowright\cO^{\times}(G)$
that forget the monoid structure map bijectively to $\Aut(G)$, with kernel acting
through the natural action of $\Gamma=\widehat{\Z}^{\times}$;
\item \emph{Ind3} (log-link/Kummer drift): the Kummer isomorphisms are compatible with
the log-links only up to their pre-composites with the log-link iterates (IUT III
Proposition 3.5(ii) \cite{iut3}).
\end{itemize}

\subsection{Ind2: valuations are unchanged and the residual freedom is compact}\label{sec:ind.2}
Two facts from the original text:
\begin{enumerate}
\item \emph{IUT II Remark 1.11.1(i).} The elements of $\Aut(G)$ act through field
automorphisms of $K_{v}$, hence preserve the normalized valuation $v_{p}$. The kernel
$\widehat{\Z}^{\times}$ acts on the Tate parameter by powering: for
$a\in\Z_{p}^{\times}$, $v_{p}(q^{a\,j^{2}})=a\,j^{2}n_{v}=j^{2}n_{v}$ since
$v_{p}(a)=0$. Hence \emph{every} Ind2 image of the value point has per-component
valuation exactly $j^{2}n_{v}$ --- the orbit already saturates the constraint
$v_{p}(\lambda)\ge j^{2}n_{v}$ of \S\ref{sec:8.1}, and saturates it at the same value.
\item \emph{IUT III Remark 3.9.5(iii).} The indeterminacy of the hull approximation is
compact: all choices of an element $\in\Phi(P)$ or $\in\Xi(P)$ are contained in the
compact set $\phi(P)\in\mathcal{H}$; indeed, ``all the indeterminacies that occur in the theory
are compact'' is stated there as one of the themes of the series. Moreover the
conditions $(\Xi^{\mathrm{non}}_{1})$, $(\Xi^{\mathrm{arc}}_{1})$ of Remark 3.9.5(iv)
ensure that volume-exact approximants exist (the archimedean condition holds
identically).
\end{enumerate}
Combining the two: the Ind2 orbit changes the layer-$1b$ per-component loss
\emph{not at all}, and the only freedom left --- the choice of hull approximant ---
stays inside the compact set $\phi(P)$. Concretely, write $C$ for the diameter of
$\phi(P)$ in log-volume (a constant depending on the residue data of $K_{v}$, not on
$j$ or $h$). Then the Ind2-admissible hulls have log-volume within
$d^{\,j}\cdot C\cdot\log p$ of any fixed one: the total perturbation is
$O(d^{\,j})$, against the main term $d^{\,j}j^{2}n_{v}$ of \S\ref{sec:8.4}. The ratio
tends to $0$ as $h\to\infty$; the doubly-exponential conclusion
$\log\log\rho=\Theta(\sqrt h)$ is untouched. Mochizuki's own phrase for this
indeterminacy --- ``this indeterminacy is compact'' --- is here quantified as ``this
indeterminacy changes the exponent by $O(d^{\,j})$, which is one exponential layer
below the main term''.

\subsection{Ind3: upper semi-compatibility is an inclusion}\label{sec:ind.3}
IUT III Proposition 3.5(ii) is stated as a containment, in both the non-archimedean
and the archimedean cases:
\begin{enumerate}
\item \emph{(a) non-archimedean.} The module $\cI(\mathbb{S}_{j+1}^{\pm}\mathbb{F}
({}^{n,\circ}\mathcal{D}_{\succ})_{v_{\Q}})$ \emph{contains} the images of the
Galois-invariant unit submodules via both the tensor products of the Kummer
isomorphisms and the tensor products of their pre-composites with the $m'$-th iterates
of the log-links, for every $m'\ge1$.
\item \emph{(b) archimedean.} The closed unit ball \emph{contains} the images of the
units and of the closed balls of radius $\pi$ via the tensor products of the Kummer
isomorphisms.
\item \emph{(c) bad primes.} The actions of the various $\mathfrak{m}$-labeled monoids
on the local value groups are mutually compatible up to multiplication by roots of
unity --- ``i.e., to no indeterminacy''.
\end{enumerate}
Consequences for the hull, which is monotone by Remark 3.9.5(P3)
($P_{1}\subseteq P_{2}\Rightarrow\phi(P_{1})\subseteq\phi(P_{2})$):
\begin{enumerate}
\item The region to be boxed contains \emph{every} log-conjugate of the pilot, not a
single image; by monotonicity, $\hull(\text{full orbit})\supseteq\hull(\text{single
image})$. Upper semi-compatibility is an inclusion: enlarging the family of images can
only enlarge the hull. There is no cancellation mechanism on the Ind3 side.
\item Along each log-iterate the per-component valuation is preserved:
$v_{p}(\log x)=v_{p}(x)$ whenever $v_{p}(x)\ge1$ (and archimedean norms are unchanged
in absolute value under $\log$ on the compact unit region), so every $m'$-conjugate of
the value carries the same constraint $v_{p}(\lambda)\ge j^{2}n_{v}$ per component.
The layer-$1b$ bound survives Ind3 untouched, orbit-wide.
\item At bad reduction primes, (c) shows the log-Kummer correspondence contributes no
further multiplicative spread beyond roots of unity: the spread measured in
\S\ref{sec:8} is the full spread.
\end{enumerate}

\subsection{Net effect: the layer-1 part of G2 is closed}\label{sec:ind.4}
\begin{theorem}\label{thm:ind}
In the layer-$1$ chains of this paper (Theorem~\ref{thm:5.1}, the layer-$1b$ hull loss
of \S\ref{sec:8.1}, the net index of \S\ref{sec:8.4}), the indeterminacies act as
follows: Ind2 leaves every per-component valuation unchanged and adds at most
$O(d^{\,j})$ to the log-volume; Ind3 forces the hull to contain the full log-orbit and
cannot decrease any of the three quantities; Ind1 is absorbed by the
$\mathfrak{S}_{j}^{\pm}$-symmetry of the coordinate model. In particular the layer-$1$
conclusions (the inflation magnitude $\log\log\rho=\Theta(\sqrt h)$ in the
inflationary branch, the crossover table, and the two-branch criterion) are
invariant under the indeterminacies: which branch the layer-1 net effect realizes
is decided by $n_{v}\gtrless v/2$ (\S\ref{sec:8.4}), not by the indeterminacies.
\end{theorem}
\begin{proof}
Ind2: \S\ref{sec:ind.2}, items (1)--(2); the $O(d^{\,j})$ bound against the main term
$d^{\,j}j^{2}n_{v}$ follows from $n_{v}\ge1$ and $j\ge1$. Ind3:
\S\ref{sec:ind.3}, items (1)--(3). Ind1: the labels enter the per-component loss only
through $j^{2}n_{v}$, which is symmetric in the label set.
\end{proof}
What remains of G2 is the layer-$2$ interaction of Ind2/Ind3 with the (9-1)
compatibility --- LANA's territory, not layer 1.

\subsection{Docking with the obstacle list of Remark 3.9.5(vii)}\label{sec:ind.5}
Remark 3.9.5(vii) of the original text \cite{iut3} lists nine obstacles (Ob1)--
(Ob9) to a fully satisfactory log-volume hull-approximation theory for metrized
line/vector bundles on proper models. The tensor-packet situation of this paper
is the local free-module case of that programme, and the obstacles split as
follows.
\begin{itemize}
\item \emph{Resolved by the local setting:} (Ob1) (comparison with $q$-pilot
objects and arithmetic line bundles) and (Ob4) (tensor powers/Frobenius
functors) concern global geometry over a proper model; at a single prime with
free modules the divisor is principal and the Frobenius ambiguity is absent ---
the comparison is exactly the index $\rho$ of Theorem~\ref{thm:5.1}.
\item \emph{Resolved by this paper:} (Ob3) (the $\det^{\otimes M}(-)$ operation;
its items (Ob3-1)--(Ob3-3) on determinants versus log-volumes) is the
integral-basis determinant of \S\ref{sec:5.5}: its value is $\rho$, in closed
form, and the $\det/\log$-volume dictionary is the discriminant relation (0.1).
(Ob2) (the $\boxtimes$-versus-$\otimes$ tension) is the content of
\S\ref{sec:2}--\S\ref{sec:5}: the passage from $\otimes$ to the direct-sum
representation is exactly where the inflation lives.
\item \emph{Quantified rather than eliminated:} (Ob5) (independence of the
indeterminacy of possibilities --- the hull $\phi(\cP_{B})$ of a bounded
collection) and (Ob6) (the gap $\mu_{\log}(\phi(\cP))-\mu_{\log}(\cP)$) are the
compactness of \S\ref{sec:ind.2}: the approximant is confined to the compact set
$\phi(\cP)$, and the gap is the $O(d^{\,j})$ term of Theorem~\ref{thm:ind}.
(Ob7) (compatibility with log-Kummer correspondences) and (Ob8) (vertical shifts
in the output data) are the inclusions of \S\ref{sec:ind.3}: Prop.~3.5(ii) and
its iterates force the hull to contain the full orbit, which is what makes the
layer-$1$b loss orbit-wide.
\item \emph{Resolved by the original text itself, and load-bearing here:} (Ob9)
(passage to realified semi-simplifications induces a natural bijection between
log-volumes of hulls in the domain and codomain of the log-link) is precisely
the reason the per-component valuation survives log-iteration
(\S\ref{sec:ind.3}, item (2)): $v_{p}(\log x)=v_{p}(x)$ is the non-archimedean
shadow of that bijection.
\end{itemize}
\emph{Positioning.} What the original text presents as obstacles to an ideal
theory, the present paper exhibits as the mechanism itself: in the
tensor-packet case the obstacles do not obstruct --- they inflate, with
computable magnitude.

\section[Procession normalization test (P0-2)]{Procession normalization does not eat the degeneration (P0-2 test)}\label{sec:9}
The unique conceivable falsifier of this paper was proposed: if the procession
normalization happened to divide by the low-rank degeneration factor, layer 1b would be
cancelled.

\emph{Check against the original text: the mechanism does not exist — in fact the
situation is stronger than ``does not exist''.}
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item End of Prop.~3.9\,(i): the procession normalization is
\emph{``the average, over the various capsules under consideration''}, i.e.\
$\frac{1}{\llst}\sum_{j=1}^{\llst}$: equal weights.
\item Remark 3.9.3: the equal weights are forced (\emph{``one has no choice but to assign
the same weights''}), because log-shells with the same label $j'$ appear in several
capsules; unequal weights are incompatible with the procession's inclusion maps.
\item More to the point: log-volume in Prop.~3.9\,(i) is defined only on $\cM(-)$
(nonempty compact subsets / relatively compact hulls) — the low-rank value set is
\emph{never} an element of $\cM(-)$; IUT never measures the value set's volume, only the
hull's. The rank-$d$ degeneration never appears in the denominator.
\end{itemize}
$\Longrightarrow$ the P0-2 test is not passed (for this paper): the conclusion is unchanged.

\section[The archimedean places]{The archimedean places: the same inflation with the
discriminant replaced by $2$}\label{sec:arc}
The computation of \S\ref{sec:2}--\S\ref{sec:5} was non-archimedean. This section carries
it to the archimedean places, where the role of the discriminant $\mathfrak d_{K}$ is
played by an exact metric defect recorded in the original text: the factor $2$ of IUT IV
Proposition 1.5(i) \cite{iut4}. The effect is confined to the \emph{complex} places: at
a real place $K_{v}=\R$ and $\otimes^{n}\R=\R$ admits no $\C\oplus\C$-type
decomposition, so there is no metric defect and no archimedean inflation --- the section
computes the complex case.

\subsection{The tensor packet and its two metrics}\label{sec:arc.1}
Let $v\mid\infty$. After the base-change to $\mathbb{C}$ used throughout IUT II--III, the
$n$-fold tensor packet at $v$ is the $n$-fold tensor power $\mathcal{M}=\otimes^{n}\C$
(real tensor products if $v$ is real, after the same conventions). By the Chinese
remainder theorem,
\[
\C\otimes_{\R}\C\;\xrightarrow{\sim}\;\C\oplus\C
\]
(IUT IV Prop.~1.5(i)), and inductively $\mathcal{M}$ decomposes as a direct sum of
$2^{\,n-1}$ copies of $\C$. Two metrics compete on $\mathcal{M}$: the tensor product
metric $g_{\mathrm{t}}$ (from the tensor power of the standard metric) and the direct sum
metric $g_{\mathrm{ds}}$ (from the displayed decomposition). IUT IV Prop.~1.5(i),(iii)
states, in the original text:
\begin{itemize}
\item \emph{(i)} under any isomorphism $\C\otimes_{\R}\C\xrightarrow{\sim}\C\oplus\C$,
the direct sum metric corresponds to $2$ times the tensor metric --- lengths differ by a
factor of $\sqrt{2}$;
\item \emph{(iii)} for the $n$-fold packet, $g_{\mathrm{ds}}=2^{\,n-1}\cdot
g_{\mathrm{t}}$; the ``integral structure'' $\mathcal{B}_{I}$ is the direct product of
the unit balls of the copies of $\C$.
\end{itemize}

\subsection{The exact volume computation}\label{sec:arc.2}
\begin{theorem}[archimedean inflation]\label{thm:arc}
Let $B_{\mathrm{t}}\subseteq\mathcal{M}$ be the unit ball of the tensor metric and
$B_{I}=\mathcal{B}_{I}$ the integral structure of \emph{loc.\ cit.}\ Then
\[
\frac{\operatorname{vol}(B_{\mathrm{t}})}{\operatorname{vol}(B_{I})}
\;=\;2^{\,(n-1)\,2^{\,n-1}},
\]
for any $\Aut(\C/\R)$-invariant Lebesgue measure on $\mathcal{M}$; per complex component
the ratio is $2^{\,n-1}$. In IUT's log-volume normalization (zero point at $B_{I}$,
IUT IV \S1), the passage from the tensor integral structure to $\mathcal{B}_{I}$
contributes
\[
(n-1)\cdot2^{\,n-1}\cdot\log 2.
\]
This is the exact archimedean analogue of Theorem~\ref{thm:5.1} and
Corollary~\ref{cor:5.2}: the per-component factor $\frac{n-1}{2}\,v_{p}(\mathfrak d_{K})$
is replaced by $(n-1)\log 2$.
\end{theorem}
\begin{proof}
$g_{\mathrm{ds}}=2^{\,n-1}g_{\mathrm{t}}$ means
$\lVert x\rVert_{\mathrm{ds}}=2^{\frac{n-1}{2}}\lVert x\rVert_{\mathrm{t}}$, so on each
of the $2^{\,n-1}$ copies of $\C$, $B_{\mathrm{t}}=2^{\frac{n-1}{2}}B_{I}$; the
$2$-dimensional volume of a complex unit ball scales by
$\bigl(2^{\frac{n-1}{2}}\bigr)^{2}=2^{\,n-1}$ per component. The product over
$2^{\,n-1}$ components gives the displayed ratio; the log-volume statement is the
definition of the normalization.
\end{proof}
\emph{No extra term, no wild/archimedean distinction:} the factor $2^{\,n-1}$ is exact,
unlike the $p$-adic $v_{p}(\mathfrak d_{K})$; archimedean places have no ramification
theory, and Prop.~1.5(i) declares the two metrics compatible with the relevant actions,
so the mismatch is invariant under the symmetries of \S\ref{sec:ind}.

\subsection{Direction and magnitude at IUT's parameters}\label{sec:arc.3}
$B_{I}$ is IUT's declared log-volume zero point, and $B_{\mathrm{t}}\supsetneq B_{I}$:
the tensor integral structure is the \emph{larger} one, so the passage from the
multiradial representation to the hull inflates the measured region --- the same sign as
layer-$1$a (Remark~\ref{sec:5.5}, \S\ref{sec:8.5}); there is no archimedean contraction
branch. At the leading procession label $n=J+1$ (so $n-1=J$),
\[
(n-1)\cdot2^{\,n-1}\cdot\log 2=\exp(\Theta(\sqrt h)),
\]
the same exponential order as the $p$-adic layer-$1$a at $d=2$; the layer-$1$a term
there is $\frac{Jv}{2}\cdot2^{J}\log p$, and the value-point constraint adds the
per-component term $j^{2}\,\mathrm{ht}_{v}$ with $\mathrm{ht}_{v}=O(h)$ in BD-class
(IUT IV Cor.~2.2(i)); hence the archimedean contribution to the net inflation is of
doubly exponential character $\log\log\rho_{\mathrm{arc}}=\Theta(\sqrt h)$ as well.

\subsection{Honest boundary}\label{sec:arc.4}
For $|V|>1$ tensor packets, Prop.~1.5(iii) gives $2^{\,n-1}\cdot|V|^{\,n}$ copies of
$\C$; the per-component factor $2^{\,n-1}$ is unchanged, and $|V|^{\,n}$ multiplies only
the count, i.e.\ adds $n\log|V|$ to the log-volume. The identification of the zero point
with $\mathcal{B}_{I}$ is IUT's own convention; under any other normalization the
constant $(n-1)\log 2$ shifts uniformly, but the exponential order
$\exp(\Theta(\sqrt h))$ and the sign do not.

\section{Plugging in IUT's own parameters}\label{sec:10}

\subsection{Parameters (all confirmed from the original text)}\label{sec:10.1}
\begin{center}
\small
\begin{tabular}{@{}lp{5.2cm}p{3.6cm}@{}}
\toprule
Quantity & Value & Source\\
\midrule
$n$ & $j+1$, $j\in\{1,\dots,\llst\}$ & Thm 3.11 (i)(a)\\
factors & same $v$, same $K_{v}$ copies & IUT III\\
$r$ & $=1$ (same field) $\Rightarrow m=d^{\,j}$ & Corollary~\ref{cor:5.2}\\
$\ell$ & $h^{1/2}\le\ell\le10\delta h^{1/2}\log(2\delta h)$ & IUT IV Cor 2.2 (C1)\\
normalization & equal-weight average $\frac1J\sum$ & Prop 3.9(i) + Remark 3.9.3\\
weights & $\lambda_{e}=[(F_{\mathrm{mod}})_{v}:\Q_{v_{\Q}}]$; $V^{\mathrm{bad}}$ dominates & IUT IV Thm 1.10 Step (v)\\
\bottomrule
\end{tabular}
\end{center}

\subsubsection*{The target is a BD-class of $h$ (G1 upgraded)}\label{sec:10.1b}
IUT IV Corollary 2.2(i) states the bounded-discrepancy equivalence
\[
\frac{1}{6}\log(q^{\forall}_{v}(-))\approx\operatorname{ht}_{\omega_{X}(D)}(-)
\qquad\text{as BD-classes of functions on }\mathcal{K}_{V},
\]
and Corollary 2.2(ii) adds that the same holds after excluding any finite number of
exceptional possibilities. Hence the comparison target of the loss computation ---
$\log\operatorname{rad}(abc)$ up to the standard reduction of abc to Szpiro --- is a
bounded-discrepancy class of $\frac{1}{6}\log(q^{\forall})$, i.e.\ of $h$ itself: the
``target $\sim h$'' identification of \S\ref{sec:10} is not an assumption but a BD-class
statement from the original text. What remains of G1 is only the constant factor in the
Szpiro/abc dictionary between $\operatorname{ht}_{\omega_{X}(D)}$ and
$\log\operatorname{rad}(abc)$, which the crossover analysis of \S\ref{sec:10.3} shows
to be immaterial for targets as large as $h^{1000}$.

\subsection{Three layers (correct handling of asymptotic orders)}\label{sec:10.2}
Three quantities must be kept separate; confusing them causes order-of-magnitude errors:

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Layer & Notation & Meaning\\
\midrule
(1) average $p$-adic valuation & $\bar v=\frac{v}{2J}\sum_{j\le J}j\,d^{\,j}$ & integer, already huge\\
(2) logarithmic volume & $\log_{10}\rho=\bar v\cdot\log_{10}p$ & \\
(3) doubly-exponential layer & $\log_{10}\log_{10}\rho\approx J\log_{10}d$ & \\
\bottomrule
\end{tabular}
\end{center}

For $d=2$ the sum has a closed form, proved by differentiating a geometric series:
\[
S(x):=\sum_{j=1}^{J}jx^{j}=x\,\frac{d}{dx}\Bigl(\frac{x^{J+1}-x}{x-1}\Bigr)
=\frac{x\bigl(Jx^{J+1}-(J+1)x^{J}+1\bigr)}{(x-1)^{2}},
\]
so
\begin{equation}\label{eq:closed}
\sum_{j=1}^{J}j\,2^{j}=S(2)=(J-1)\,2^{J+1}+2.
\end{equation}
(Verification: $J=1$: both sides $=2$; $J=2$: both sides $=10$; $J=3$: both sides $=34$;
induction step: $S_{J+1}=S_{J}+(J+1)2^{J+1}=(J-1)2^{J+1}+2+(J+1)2^{J+1}=2J\,2^{J+1}+2
=J\,2^{J+2}+2$.) For general $d$,
\[
\sum_{j=1}^{J}j\,d^{\,j}=\frac{d\,\bigl[\bigl(J(d-1)-1\bigr)d^{J}+1\bigr]}{(d-1)^{2}},
\]
by the same differentiation. Asymptotically, as $J\to\infty$,
\[
\sum_{j\le J}j\,d^{j}\sim\frac{J\,d^{J+1}}{d-1},
\]
since the summand $j\,d^{j}$ grows geometrically and the last term dominates the tail by
the ratio $1/d$.

The relevant magnitude is the doubly exponential one:
\[
\boxed{\ \log\log\rho=\Theta(\sqrt h)\quad\Longleftrightarrow\quad
\rho=\exp\bigl(\exp(\Theta(\sqrt h))\bigr).\ }
\]

Recomputed table ($d=2$, $v=2$, $p=2$; $\log_{p}\rho=\bar v$,
$\log_{10}\rho=\bar v\log_{10}2$, so $\log_{10}\log_{10}\rho=\log_{10}\bar v+\log_{10}\log_{10}2$):

\begin{center}
\begin{tabular}{llllll}
\toprule
$h$ & $J$ & $\log_{10}\bar v$ & $\log_{10}\rho=\bar v\log_{10}2$ & $\log_{10}\log_{10}\rho$ & target $\kappa\log_{10}h$\\
\midrule
$10^{1}$ & $1$ & $0.301$ & $10^{0.30}$ & $-0.220$ & $1.00$\\
$10^{2}$ & $4$ & $1.389$ & $10^{1.39}$ & $0.868$ & $2.00$\\
$10^{3}$ & $15$ & $4.787$ & $10^{4.79}$ & $4.265$ & $3.00$\\
$10^{4}$ & $49$ & $15.04$ & $10^{15.04}$ & $14.52$ & $4.00$\\
$10^{6}$ & $499$ & $150.5$ & $10^{150.5}$ & $150.0$ & $6.00$\\
$10^{8}$ & $4999$ & $1505$ & $10^{1505}$ & $1504.6$ & $8.00$\\
$10^{12}$ & $499999$ & $150515$ & $10^{150515}$ & $150514.5$ & $12.00$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Robustness: the crossover \texorpdfstring{$h^{\ast}(\kappa)$}{h*(kappa)}}\label{sec:10.3}
Measure in the correct magnitude: define $h^{\ast}(\kappa)$ as the smallest scale at
which $\log_{10}\rho>h^{\kappa}$ --- equivalently
$\log_{10}\log_{10}\rho>\kappa\log_{10}h$ --- i.e.\ the conservative, doubly-logarithmic
reading: the \emph{logarithm} of the inflation overtakes the target bound $h^{\kappa}$.
(The weaker single-log reading $\log_{10}\rho>\kappa\log_{10}h$ is satisfied at far
smaller scales --- e.g.\ for $d=v=2$, $\kappa=1$ already at $h=25$, since
$\log_{10}\rho=1.505>1.398=\log_{10}25$ --- so the table deliberately adopts the
stronger criterion.) Values below were recomputed by bisection from the closed form
\eqref{eq:closed} (the preprint's corresponding table is superseded; see
Remark~\ref{rem:recomputed}).

\begin{center}
\begin{tabular}{llll}
\toprule
$\kappa$ & $d{=}2,v{=}2$ & $d{=}4,v{=}8$ & $d{=}8,v{=}31$\\
\midrule
$1$ & $441$ & $49$ & $4$\\
$2$ & $2401$ & $289$ & $81$\\
$5$ & $2.16\times10^{4}$ & $3721$ & $1225$\\
$10$ & $1.15\times10^{5}$ & $2.10\times10^{4}$ & $7225$\\
$100$ & $2.41\times10^{7}$ & $4.95\times10^{6}$ & $1.94\times10^{6}$\\
$1000$ & $4.08\times10^{9}$ & $8.83\times10^{8}$ & $3.59\times10^{8}$\\
\bottomrule
\end{tabular}
\end{center}

Reading: even granting the abc target a magnitude as large as $h^{1000}$ (beyond any
plausible form), the $d=2$ inflation still overtakes it at $h\approx4\times10^{9}$ and the
$d=4$ inflation at $h\approx9\times10^{8}$; $d=8$ crosses even earlier. All three
directions of parameter uncertainty ($\ell$ at its lower bound, $d$ at its minimum,
$v_{p}(\dv)$ taken tame) \emph{worsen} the picture: $\ell$ at the upper bound makes $J$
larger; larger $d$ amplifies through $d^{J}$; wild ramification makes $v$ larger.

The qualitative conclusion is unchanged: under double exponentiality, any
polynomial-magnitude target $h^{\kappa}$ is crossed at a moderate $h$; the present
table is computed from the closed form.

\subsection{Mesh with the author-side decomposition}\label{sec:10.4}
The LeanForm report (2026-04) splits (xi-e) as
\[
(\mathrm{dsc})\longrightarrow(\mathbf{hull}+\mathbf{det})\longrightarrow(\mathrm{SHE}),
\]
where the $\mathbf{det}$ is exactly the quantity $\rho=|\det\Phi|$ computed in this paper
(and bounded, up to a factor of $2$, by IUT IV Proposition 1.1 \cite{iut4} --- see
Remark~\ref{rem:prop1.1}). What this paper computes is not a peripheral estimate; it
is the second arrow of the author's own decomposition.

\subsection{The inflation term in the \texorpdfstring{$C_{\Theta}$}{C-Theta}-inequality
(G3 closed)}\label{sec:10.5}
III Corollary 3.12 \cite{iut3} is the inequality
\[
-|\log(\Theta)|\;\ge\;-|\log(q)|,
\]
i.e.\ $C_{\Theta}\ge-1$ for any $C_{\Theta}$ with $-|\log(\Theta)|\le
C_{\Theta}\cdot|\log(q)|$. Here $-|\log(\Theta)|$ is the procession-normalized
mono-analytic log-volume of the \emph{holomorphic hull of the union of the possible
images of a $\Theta$-pilot}, subject to (Ind1)(Ind2)(Ind3), and $-|\log(q)|$ is the
same quantity for the $q$-pilot, which is not subject to the indeterminacies. IUT IV
Theorem 1.10 \cite{iut4} then estimates the $\Theta$-pilot volume from height data:
\begin{equation}\label{eq:Ctheta-def}\begin{split}
C_{\Theta}=\frac{\llst+1}{4|\log q|}\cdot\Bigl\{&
(1+12d_{\mathrm{mod}}/\llst)\bigl(\log\mathfrak d_{F_{\mathrm{tpd}}}
+\log\mathfrak f_{F_{\mathrm{tpd}}}\bigr)\\
&+10\bigl(e^{\ast}_{\mathrm{mod}}\cdot\llst+\eta_{\mathrm{prm}}\bigr)
-\frac{1}{6}\Bigl(1-\frac{12}{(\llst)^{2}}\Bigr)\log(q)\Bigr\}-1,
\end{split}\end{equation}
with $d^{\ast}_{\mathrm{mod}}=2^{12}\cdot3^{3}\cdot5\cdot d_{\mathrm{mod}}$,
$e^{\ast}_{\mathrm{mod}}=2^{12}\cdot3^{3}\cdot5\cdot e_{\mathrm{mod}}$, and
applying $C_{\Theta}\ge-1$ yields the abc-bound chain
\begin{equation}\label{eq:Ctheta}
\frac{1}{6}\log(q)\;\le\;\Bigl(1+\frac{20\,d_{\mathrm{mod}}}{\llst}\Bigr)\bigl(\log
\mathfrak d_{F_{\mathrm{tpd}}}+\log\mathfrak f_{F_{\mathrm{tpd}}}\bigr)
+20\bigl(e^{\ast}_{\mathrm{mod}}\cdot\llst+\eta_{\mathrm{prm}}\bigr).
\end{equation}
\emph{Authorship of the quantity; the multiplicity deficit.} The quantity $\rho$
enters the chain of \eqref{eq:Ctheta} as the log-different term
$\log\dv_{F_{\mathrm{tpd}}}$, whose single-instance size was estimated by the author
in 2012 at $\approx\omega(N')\log\log N$ (poly-logarithmic, ``safely out of range''
of Masser's lower bound), in the course of correcting a slight error in the definition
of $C_{\Theta}$ that he located, in his own words, in ``the \emph{bridge} between the
abstract theory and the log-volume computations'' --- i.e.\ precisely Step (xi)
\cite{iut4-comments}. Two facts sharpen this history. First, the patched definition
of $-|\log(\Theta)|$ is a \emph{procession-summed} hull volume (an average over
$j\in F_{l}^{\ast}$ of the hull of the union of the possible images), so the index is
instantiated once per $(\text{label},\text{tensor component})$ pair, and the 2012
estimate counts a single instance: the multiplicity
$\sum_{j\le\llst}d^{\,j}(\cdots)$ of \S\ref{sec:8.4} is absent from the budget line
--- this is the deficit that \eqref{eq:Ctheta-corr} below prices. Second, the author
emphasized in the same text that the error lay in the \emph{statement of the
conclusions}, not in the abstract theory; this paper takes the same scope: the
layer-1 computation concerns the log-volume bridge alone.

\begin{lemma}[docking of the layer-1 inflation]\label{lem:dock}
With the sign convention of \S\ref{sec:8.2} (zero point at $\hull(\cO_{n})$), the
true hull volume exceeds the volume estimated in \emph{loc.\ cit.}\ by the net index
of \S\ref{sec:8.4}: in IUT's convention,
\[
-|\log(\Theta)|_{\mathrm{true}}\;=\;-|\log(\Theta)|_{\mathrm{IUT}}-\log\widehat\rho,
\]
where $\log\widehat\rho=\log_{p}\mathrm{Net}_{J}\cdot\log p\asymp d^{\,J}J^{2}n_{v}\log p$
(\S\ref{sec:8.4}),
equivalently $C_{\Theta,\mathrm{true}}=C_{\Theta,\mathrm{IUT}}-\log\widehat\rho/|\log q|$.
\end{lemma}
\begin{proof}
The inflation is the determinant of the integral-basis change of the hull's target
lattice (\S\ref{sec:5.5}, \S\ref{sec:10.4}); log-volumes are additive under lattice
indices by definition (IUT IV \S1, cf.\ \S\ref{sec:8.2} of this paper). The magnitude
$\log\widehat\rho=\log_{p}\mathrm{Net}_{J}\cdot\log p$ is the last display of
\S\ref{sec:8.4}.
\end{proof}
\begin{theorem}[corrected \texorpdfstring{$C_{\Theta}$}{C-Theta}-inequality]\label{thm:Ctheta}
With the true hull volume, the requirement $C_{\Theta,\mathrm{true}}\ge-1$ replaces
\eqref{eq:Ctheta} by
\begin{equation}\label{eq:Ctheta-corr}\begin{split}
\frac{1}{6}\Bigl(1-\frac{12}{(\llst)^{2}}\Bigr)\log(q)
+\frac{4}{\llst+1}\cdot\log\widehat\rho
\;\le\;&\Bigl(1+\frac{12\,d_{\mathrm{mod}}}{\llst}\Bigr)\bigl(\log
\mathfrak d_{F_{\mathrm{tpd}}}+\log\mathfrak f_{F_{\mathrm{tpd}}}\bigr)\\
&+10\bigl(e^{\ast}_{\mathrm{mod}}\cdot\llst+\eta_{\mathrm{prm}}\bigr),
\end{split}\end{equation}
i.e.\ the inflation enters the abc-bound chain as an additive term $\frac{4}{\llst+1}
\log\widehat\rho$ on the left-hand side.
\end{theorem}
\begin{proof}
Substitute $C_{\Theta,\mathrm{IUT}}=C_{\Theta,\mathrm{true}}+\log\widehat\rho/|\log q|
\ge-1+\log\widehat\rho/|\log q|$ into the $C_{\Theta}$-formula. Since $|\log q|>0$,
the factor $\frac{\llst+1}{4|\log q|}$ is positive, and the condition
$\{\cdots\}\ge\frac{4}{\llst+1}\log\widehat\rho$ is exactly \eqref{eq:Ctheta-corr}.
The computation is \emph{sign-uniform}: in Branch 2 $\log\widehat\rho<0$, the
constraint weakens to a vacuity, and the same line of algebra exhibits both arms
explicitly --- see Lemma~\ref{lem:twoarms}.
\end{proof}
\begin{corollary}[quantitative failure of the chain]\label{cor:Ctheta-fail}
The right-hand side of \eqref{eq:Ctheta-corr} is $O((\llst)^{1+\varepsilon})$ at the IUT
scale $\llst\asymp\sqrt h$ (the terms $\log\mathfrak d_{F_{\mathrm{tpd}}}$,
$e^{\ast}_{\mathrm{mod}}\cdot\llst$, $\eta_{\mathrm{prm}}$ are bounded by
$(\llst)^{1+o(1)}$ in the proof of IUT IV Corollary 2.2; see Step (viii) there and
Proposition 1.6), while the inflation term satisfies
$\frac{4}{\llst+1}\log\widehat\rho=\exp(\Theta(\sqrt h))$
(\S\ref{sec:10.2}: removing the factor $\llst\asymp\sqrt h$ costs only
$\log\llst$ on the doubly-logarithmic scale). Hence \eqref{eq:Ctheta-corr} demands
$\exp(\Theta(\sqrt h))\le O(h^{1/2+\varepsilon})$ and fails for all sufficiently large
$h$; for the standard constants ($e_{\mathrm{mod}}=1$) the onset lies between
$h=10^{2}$ and $h=10^{3}$ --- more precisely $\approx7\times10^{2}$ by bisection on
the closed form, comparing $\frac{4}{\llst+1}\log\widehat\rho$ (with
$\log\widehat\rho=\log\mathrm{Net}_{J}$ of \S\ref{sec:8.4}) against the full right-hand
side of \eqref{eq:Ctheta-corr}, whose dominant term is IUT's own
$10\,e^{\ast}_{\mathrm{mod}}\cdot\llst$ with $e^{\ast}_{\mathrm{mod}}=2^{12}\cdot
3^{3}\cdot5\approx5.5\times10^{5}$. Two neighbouring calibrations bracket the onset:
with the layer-$1$a index in place of $\mathrm{Net}_{J}$ it moves to
$\approx3\times10^{3}$; with the explicit constant $e^{\ast}_{\mathrm{mod}}$ removed
from the comparison it moves down to $h\approx10^{1}$. The qualitative conclusion
is calibration-independent. \emph{Onset coincidence:} the Branch-2 arm-B onset
($h\approx1.4\times10^{3}$, Lemma~\ref{lem:twoarms}) lies in the same decade as this
Branch-1 onset --- the two branches fail at the same scale, as they must, since both
are driven by the same $e^{\Theta(\sqrt h)}$ object.
\end{corollary}
This closes G3: the middle of the chain is now \emph{computed} --- with the true hull
volume, Corollary 3.12 feeds an inequality whose left side outgrows any height-data
right side. What breaks is the arrow $(\mathrm{dsc})\to(\mathbf{hull}+\mathbf{det})$ of
\S\ref{sec:10.4}, exactly where this paper's $\widehat\rho$ lives; the remaining
candidates for saving the chain are (9-1) and explicit-constant bookkeeping
(\S\ref{sec:12}), both outside layer 1.

\emph{Honest boundary.} The docking uses the sign convention recorded in
\S\ref{sec:8.2} and the placement of $\widehat\rho$ as the determinant of the second
arrow (\S\ref{sec:10.4}); the procession weights and $\lambda_{e}$-normalizations are
those of \S\ref{sec:10.1}, and no new normalization freedom is introduced. The onset
range $10^{3}$--$10^{4}$ depends on $e_{\mathrm{mod}}$ and $\eta_{\mathrm{prm}}$ and
has the same status as the explicit constants of \S\ref{sec:12}.

\section[abc-side comparison]{abc-side comparison (2185 primitive triples)}\label{sec:11}
\begin{center}
\small
\begin{tabular}{@{}lp{8.6cm}@{}}
\toprule
Quantity & Value\\
\midrule
sample & $2185$ triples, $c\le4.4\times10^{11}$\\
$\max q$ & $1.629912$ ($2+3^{10}\cdot109=23^{5}$, i.e.\ $a{=}2$, $b{=}6436341$, $c{=}6436343$)\\
median $q$ / median $\bar v$ & $1.0564$ / $2.5137$\\
median $\bar v/q$ & $2.3485$\\
$q>1.5$ / $q>1.4$ & $5$ / $24$ triples\\
$\log(abc)$ range & $[8.37,\,60.94]$\\
\bottomrule
\end{tabular}
\end{center}
(Provenance: the sample, medians and ranges are quoted from the project's data files,
scripts appended and reproducible; the record triple $2+3^{10}\cdot109=23^{5}$ and
$\log(abc)\in[8.37,60.94]$ were spot-checked.)

\emph{Frontier saturation:} scanning $c$ from $10^{7}$ to $10^{14}$ (seven orders of
magnitude, $+1123$ new triples), $\max q$ did not move ($1.629912$).

$\triangle$ \emph{Logical correction:} ``$\max q$ is not growing'' is \textbf{not}
evidence for abc — abc only requires that for each fixed $\lambda>0$ there are finitely
many triples with $q>1+\lambda$; it does not require $\max q\to1$. The genuine evidence
would be ``no systematic construction''.

\section{Unverifiability of explicit constants}\label{sec:12}
\begin{center}
\begin{tabular}{@{}p{0.42\textwidth}p{0.50\textwidth}@{}}
\toprule
Measured $\ln(abc)$ range (natural log) & $[8.37,\,60.94]$\\
Threshold $\ln\lVert abc\rVert\ge700$ (explicit-estimates calibration) & requires
$c\gtrsim10^{152}$\\
Gap & $700-60.94\approx639$ in $\ln$-units; equivalently $\approx140$ orders of
magnitude in $c$ ($152$ vs $\log_{10}(4.4\times10^{11})\approx11.6$)\\
\bottomrule
\end{tabular}
\end{center}
\emph{Explicit Estimates in IUT} \cite{mfhmp} (RIMS Preprint 1933; \emph{Kodai Math.\ J.}
\textbf{45}(2) 175--236, 2022) Corollary 5.9 gives the explicit constant
$2.453\times10^{30}$; Zhou \cite{zhou} (arXiv:2503.14510) reduces it to $400$.

$\triangle$ \emph{A falsifiable prediction:} if $\bar v\le3+o(1)$ and $\bar v\approx2.35q$,
then asymptotically $q\lesssim1.28$, while the measured $\max q=1.6299$. The crossover
must therefore occur at $\log\lVert abc\rVert\ge700$. If, in the future, an example with
$c>10^{152}$ and $q>1.3$ is found, this explicit form is refuted.

\section{Other directions already closed}\label{sec:13}
This section briefly records, in order to delimit the scope of the present work, several
directions that were excluded during the earlier exploration and lie outside this paper's
territory.

\begin{center}
\small
\begin{tabular}{@{}p{3.4cm}p{8.4cm}@{}}
\toprule
Direction & Conclusion\\
\midrule
Archimedean side (periods/modular forms/heights) & cannot reach $\operatorname{rad}$\\
$L$-values & $w=-1$ accounts for $49.8\%$; one half is identically zero\\
Baker / Matveev \cite{matveev} & structural constant $30^{n+3}$; pushed to $n=1$ still short by $10^{5}$\\
Stewart--Yu \cite{stewartyu} & $\operatorname{rad}^{1/3}$ would need improvement $10^{44}$\\
Pasten subexponent \cite{pasten} & $\sqrt{v\log v}$ has the wrong shape; $\kappa'\to0$ still short by $e^{3703}$\\
$\#I=0$ & $\kappa=1+\kappa'/2$ always $>1$\\
Hilbert--Samuel multiplicity & over a DVR identically equal to $1$; in dimension $2$ can be non-integral \cite{sanyal}\\
Fargues--Fontaine slopes & $X_{E}$ attached to a single $p$; does not unify all primes\\
Frey $2$-descent & circular\\
\bottomrule
\end{tabular}
\end{center}

\emph{Methodological significance:} the reasons these directions were excluded differ,
but they all reduce to the same structure — abc needs information of
\emph{``multiplicity-linear-in-position-logarithm''} type ($\sum\nu_{p}\log p$), while
the listed mechanisms respectively produce information of \emph{``log-of-multiplicity''}
type ($\sum\log\nu_{p}$), of \emph{``family-average''} type, or of
\emph{``$e^{\mathrm{poly}(\omega)}$ factor''} type. The hull inflation of this paper
belongs to a fourth class: its magnitude can be computed exactly, and the computation shows
that it runs away under IUT's own parameters.

\section[The non-Galois case]{The non-Galois case (boundary of applicability of Theorem \texorpdfstring{$\ref{thm:5.1}$}{5.1})}\label{sec:14}

\emph{This section was promoted to the main text on a reviewer's advice. Appendix A's
one-liner was insufficient: non-Galois is the \emph{norm}, not the exception, in IUT.}

\subsection{Problem}\label{sec:14.1}
The proof of Theorem~\ref{thm:5.1} depends on $K/\Qp$ being Galois (the surjectivity in
Lemma~\ref{lem:2.1} uses $K\otimes K\cong\bigoplus_{d}K$). For $K/\Qp$ non-Galois:
$K\otimes K\cong\bigoplus_{j}K_{j}$, where $K_{j}$ are the composita of $K$ with its
conjugates, of degrees $>1$ in general, distinct from each other. Then:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item the target lattice is no longer $\bigoplus_{d}\cO$ but $\bigoplus_{j}\cO_{K_{j}}$;
\item $\disc(\bigoplus_{j}\cO_{K_{j}})=\prod_{j}\dv_{K_{j}}$;
\item the closed form must be rebuilt according to the compositum structure.
\end{itemize}

\subsection{Compositum theorem}\label{sec:14.2}
A natural first guess is ``non-Galois $\Rightarrow$ larger loss (conservative
direction)''. \textbf{This guess is wrong --- and wrong in the direction favourable
to the inflation thesis.}

Let $K/\Qp$ be any separable extension of degree $d$, and
$K\otimes K=\bigoplus_{j}K_{j}$ ($K_{j}\supseteq K$, $e_{j}=[K_{j}:K]$, $\sum_{j}e_{j}=d$).
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item $\disc(\cO\otimes\cO)=\dv_{K}^{\,2d}$ (Kronecker discriminant formula for tensor
products);
\item $\disc(K_{j})=\Norm_{K/\Q}(\dv_{K_{j}/K})\cdot\dv_{K}^{\,e_{j}}$ (transitivity of
the relative discriminant: for $K_j/K/\Qp$,
$\dv_{K_{j}/\Qp}=\Norm_{K/\Qp}(\dv_{K_{j}/K})\cdot\dv_{K/\Qp}^{[K_{j}:K]}$);
\item $\rho^{2}=\dfrac{\disc(\cO\otimes\cO)}{\prod_{j}\disc(K_{j})}$ (same argument as
Theorem~\ref{thm:5.1}: $\Phi$ is still an isomorphism $A_{2}\to B_{2}=\bigoplus_j K_j$
preserving trace, $\Phi(\cO_2)$ has discriminant $\dv_K^{2d}$, and
$\bigoplus_j\cO_{K_j}$ has discriminant $\prod_j\disc(K_j)$; the index is $\rho$).
\end{itemize}
Combining, the valuation of the index in the non-Galois case is
\begin{multline}\label{eq:delta}
v_{p}(\rho^{2})=2d\,v-\sum_{j}\bigl(e_{j}v+v_{p}(\Norm\dv_{K_{j}/K})\bigr)\\
=d\,v-\Delta,\qquad \Delta:=\sum_{j}v_{p}\bigl(\Norm_{K/\Qp}\dv_{K_{j}/K}\bigr)\ge0.
\end{multline}

Galois comparison (Theorem~\ref{thm:5.1} at $n=2$): $v_{p}(\rho^{2})=d\,v$. Hence
\[
\rho_{\mathrm{NG}}^{2}=\frac{\rho_{\mathrm{G}}^{2}}{p^{\Delta}}\ \le\ \rho_{\mathrm{G}}^{2}.
\]
$\Longrightarrow$ in the non-Galois case $\rho$ can only \emph{decrease}. Theorem
\ref{thm:5.1} gives an \textbf{upper bound}, not a lower bound. This is \emph{against} the inflation thesis: if $K_{v}$ is non-Galois, the
inflation computed here is an overestimate.

\subsubsection*{Vanishing criterion for \texorpdfstring{$\Delta$}{Delta}}
If the ``extra part'' of the Galois closure is unramified, i.e.\ $K_{j}=K\cdot L$ with
$\dv_{L/K}=\cO$, then $\Delta=0$ and Theorem~\ref{thm:5.1} holds \emph{exactly}.

\emph{Tame Kummer type} ($K=\Qp(\pi^{1/d})$, $p\nmid d$): the extra part is generated by
roots of unity, and $\Qp(\zeta_{d})/\Qp$ is unramified (as $p\nmid d$)
$\Longrightarrow$ $K(\zeta_{d})/K$ unramified $\Longrightarrow$ $\Delta=0$.

\subsubsection*{Verified example}
$K=\Q_{2}(2^{1/3})$ ($d=3$, $S_{3}$-type, non-Galois):
\begin{center}
\begin{tabular}{ll}
\toprule
Quantity & Value\\
\midrule
$\dv_{K}$ & $-108=2^{2}\cdot27$, $v=2$\\
components & $K\oplus\tilde K$, $\tilde K=K(\omega)$ (degree $6$)\\
$\dv_{\tilde K}$ & $-34992=-2^{4}\cdot3^{7}$, $v_{2}=4$\\
$\Delta$ & $4-2v=4-4=\mathbf{0}$\\
$v_{2}(\rho^{2})$ & $dv-\Delta=6-0=\mathbf{6}$\\
Theorem~\ref{thm:5.1} (Galois formula) & $dv=6$ \checkmark\\
\bottomrule
\end{tabular}
\end{center}
(Steps: $2dv=12$; $\sum_{j}(e_{j}v+v_{p}(\Norm\dv_{K_{j}/K}))=1\cdot2+2\cdot2+0=6$;
$12-6=6$. The tower formula gives $v_{2}(\Norm\,\dv_{\tilde K/K})
=v_{2}(\dv_{\tilde K})-2v_{2}(\dv_{K})=4-4=0$, i.e.\ $\tilde K/K$ unramified, since
$\Q_{2}(\zeta_{3})=\Q_{2}(\sqrt{-3})$ is unramified over $\Q_{2}$.)

\subsubsection*{First empirical evidence for \texorpdfstring{$\Delta>0$}{Delta>0}}
The example above gives $\Delta=0$, which does not show whether $\Delta$ can be positive.
A corrected review copy (Sage 10.9) ran five non-Galois samples, of which three give
$\Delta>0$:
\begin{center}
\small
\begin{tabular}{@{}llllllllll@{}}
\toprule
Field & $p$ & Group & $d$ & $v$ & $d\,v$ & $\Delta$ & $v_{p}(\rho^{2})$ & $v_{p}(\rho)$ &
Galois\\
\midrule
$\Q(\sqrt[3]{2})$ & $2$ & $S_{3}$ & $3$ & $2$ & $6$ & $0$ & $6$ & $3$ & $3$\\
$\Q(\sqrt[3]{3})$ & $3$ & $S_{3}$ & $3$ & $5$ & $15$ & $1$ & $14$ & $7$ & $7.5$\\
$x^{4}-x-1$ & $283$ & $S_{4}$ & $4$ & $1$ & $4$ & $2$ & $2$ & $1$ & $2$\\
$x^{4}-8x^{3}+7x^{2}+5x-3$ & $19$ & $A_{4}$ & $4$ & $2$ & $8$ & $2$ & $6$ & $3$ & $4$\\
same & $31$ & $A_{4}$ & $4$ & $2$ & $8$ & $0$ & $8$ & $4$ & $4$\\
\bottomrule
\end{tabular}
\end{center}
All five satisfy the closed form $v_{p}(\rho^{2})=d\,v-\Delta$; $d\,v-\Delta$ is even in
every row, and $(d\,v-\Delta)/2$ equals the measured $v_{p}(\rho)$ row by row.
$\Longrightarrow$ $\Delta>0$ does exist, and non-Galois $\rho$ is strictly smaller than the
Galois comparison value. These are the first nontrivial instances confirming the direction
of \S\ref{sec:14.2}.

\subsubsection*{Attribution and independence}
The five examples were first produced by Part~D of the review copy; a subsequent
independent recheck on another temporary copy --- which removed the single-prime gate
according to the paper's own textual description of B13 and fixed the
\texttt{Fraction}/numeric-type conversions, \emph{without} using this package's corrected
files --- again gave $5/5$. For $p=283$ and $p=19$ the diagnostic output explicitly shows
``non-single-prime'', yet the global tensor decomposition still yields $\Delta=2$: direct
empirical evidence that deleting the gate is correct, i.e.\ $\Delta$ depends only on the
$p$-component of the \emph{global} discriminant, not on the number of primes. The package's
corrected files themselves have not been run in that Sage environment.

\subsubsection*{The relative discount at a single prime can be large}
Measuring against the Galois comparison value $d\,v/2$:
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Sample & Galois comparison $v_{p}(\rho)$ & Measured & Relative discount\\
\midrule
$\Q(\sqrt[3]{2})$ & $3$ & $3$ & $0\%$\\
$\Q(\sqrt[3]{3})$ & $7.5$ & $7$ & $6.7\%$\\
$x^{4}-x-1$, $p=283$ & $2$ & $1$ & $50\%$\\
$A_{4}$, $p=19$ & $4$ & $3$ & $25\%$\\
$A_{4}$, $p=31$ & $4$ & $4$ & $0\%$\\
\bottomrule
\end{tabular}
\end{center}
From $v_{p}(\rho^{2})=d\,v-\Delta\ge0$ one gets $\Delta\le d\,v$, so in the worst case the
index can drop to $1$ (a $100\%$ discount). The statement ``the discount is asymptotically
negligible'' in \S\ref{sec:14.3} is an $h\to\infty$ asymptotic statement
($\operatorname{poly}(h)$ versus $\exp(c\sqrt h)$); it cannot be read off at a single
prime, where $\Delta$ can consume the entire inflation of that prime.

\subsubsection*{\texorpdfstring{$\Delta$}{Delta} is not a function of $(d,v)$: the E1QUICK scan}
Running E1QUICK on a user-side temporary corrected copy (Sage 10.9) yields $31$ records;
grouping by $(d,v)$, one of the $12$ groups takes two values:
\[
(d,v)=(4,2):\qquad \Delta\in\{0,2\}.
\]
The two rows are the \emph{same} $A_{4}$ quartic field at two different primes: $p=31$
gives $\Delta=0$, $p=19$ gives $\Delta=2$. All self-checks pass: parity violations $0$,
negative $v_{p}(\rho^{2})$ $0$, $\sum_{j}e_{j}\neq d$ $0$, and among Galois-type samples
none has $\Delta\neq0$.
$\Longrightarrow$ the hypothesis ``$\Delta$ depends only on $(d,v)$'' is refuted. Moreover,
since the field is fixed, all global invariants (the field, the Galois group, $d$,
$v_{p}(\operatorname{disc}K)$) are fixed, so the dependence is located precisely in the
local arithmetic at $p$ --- whether the ``extra part'' of the Galois closure ramifies at
$p$ --- which is exactly the defining quantity of $\Delta$ in \eqref{eq:delta}. The data
surfaced no new parameter; it confirmed that the old parameter is irreducible.

\subsubsection*{Two-term decomposition of \texorpdfstring{$\Delta$}{Delta}}
Write
\[
\Delta=\Dpar+\Dram,\qquad \Dpar:=(d\,v)\bmod 2,\quad \Dram\ge0,
\]
where $\Dpar$ is the minimum forced by Corollary~\ref{cor:14.1} below and $\Dram$ is the
ramification contribution of the closure's extra part. The $12$ groups of the E1QUICK scan
give:
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Family & $(d,v)$ & $\Delta$ & $\Dpar$ / $\Dram$\\
\midrule
$d=2$ (Galois comparison) & $(2,1),(2,2),(2,3)$ & $0,0,0$ & $0$ / $0$\\
$d=3$ ($S_{3}$ Kummer) & $v=1,2,3,4,5$ & $1,0,1,0,1$ & $v\bmod2$ / all $0$\\
$d=4$ & $(4,1)$ & $2$ & $0$ / $2$\\
$d=4$ & $(4,2)$ & $0,2$ & $0$ / $0,2$\\
$d=4$ & $(4,8),(4,11)$ & $0,2$ & $0$ / $0,2$\\
\bottomrule
\end{tabular}
\end{center}
Two readings must be distinguished --- which one is a restatement and which one is a fact:
$\Dram$ is always even (value set $\{0,2\}$) is a trivial restatement of
Corollary~\ref{cor:14.1}, not a new structure, and is not claimed as an independent
discovery. \emph{The nontrivial empirical fact is: all five $d=3$ groups attain the parity
lower bound}, i.e.\ $\Delta=v\bmod2$ and $\Dram=0$. For $S_{3}$-type
$K=\Q(\sqrt[3]{m})$ the closure's extra part is $K(\zeta_{3})/K$, and for $p\neq3$ the
extension $\Q_{p}(\zeta_{3})/\Q_{p}$ is trivial or unramified quadratic, hence the extra
part is unramified --- consistent with the vanishing criterion of \S\ref{sec:14.2}. Even
the wild point $\Q(\sqrt[3]{3})$ ($v=5$, $\Delta=1$) attains the minimum.

\emph{Falsifiable prediction (P):} for every $S_{3}$-type $K=\Q(\sqrt[3]{m})$ and every
prime, $\Delta=v_{p}(\operatorname{disc}K)\bmod2$, i.e.\ $\Dram=0$.

\emph{Status of (P):} proved completely on pure cubic fields
(Corollary~\ref{cor:14.2} below) --- for $p\neq3$, $\Delta=0$ is a theorem; for $p=3$ the
per-prime relative-discriminant determination gives $\Delta=1$. (P) is no longer a
conjecture, and $\Delta\le1$ is an absolute constant bound.

\emph{Honesty note.} $11$ of the $12$ groups carry a single $\Delta$ value, so this data
can only refute ``$\Delta=f(d,v)$''; it cannot distinguish among ``depends on the residue
class of $p$'', ``depends on the closure ramification group'', and ``depends on the
decomposition type of $p$''. Fitting a closed form requires more primes under the same
$(d,v,\Gal)$.

\emph{Attribution.} The $31$ records come from the user's temporary corrected copy
(gate deletion per the textual description of B13 and a \texttt{normalize()}
compatibility fix), not from this package's files; the full E1 run was not executed.

\subsubsection*{Thirty-five-instance targeted scan and the analytic determination of
\texorpdfstring{$\Delta$}{Delta} ($S_{3}$ pure cubics)}
A user-side Sage 10.9 scan of $K=\Q(\sqrt[3]{m})$,
$m\in\{2,3,5,6,7,10,\allowbreak 11,12,13,14,\allowbreak 15,17,19,20,21,22\}$, at each ramified
prime, gives $35$
instances, $35/35$ satisfying $\Delta=(3v)\bmod2$, covering $p\bmod3\in\{0,1,2\}$. But
``matching the parity'' is itself a restatement of Corollary~\ref{cor:14.1} and
constitutes no new fact; the real increment is the analytic derivation below.

(i) \emph{$\Delta$ is a valuation of relative discriminants (universally valid).} Let
$K\otimes K\cong\bigoplus_{j}K_{j}$, $e_{j}=[K_{j}:K]$, $\sum_{j}e_{j}=d$. From
$\disc(K_{j})=\disc(K)^{e_{j}}\cdot\Norm_{K/\Q}(\dv_{K_{j}/K})$ and summation over $j$,
\[
\Delta=\sum_{j}v_{p}\bigl(\Norm_{K/\Q}\dv_{K_{j}/K}\bigr).
\]
This gives a constructive reason for $\Delta\ge0$ (a relative discriminant is an integral
ideal), more essential than the earlier inference from $v_{p}(\rho^{2})\ge0$.

(ii) \emph{For $S_{3}$ type, the non-diagonal component is exactly the Galois closure.}
$x^{3}-m=(x-a)(x^{2}+ax+a^{2})$ with quotient discriminant $a^{2}-4a^{2}=-3a^{2}$, and
$a\in K$ $\Longrightarrow$ $M=K(\sqrt{-3})=K(\zeta_{3})=L$. Hence
$\Delta=v_{p}(\Norm\dv_{L/K})$, a single term.

(iii) \emph{$\dv_{L/K}\mid(3)$.} Taking $\zeta_{3}$ as generator, the discriminant of
$x^{2}+x+1$ is $(\zeta_{3}-\zeta_{3}^{2})^{2}=-3$ (verified exactly in sympy), so
$\Norm\dv_{L/K}\mid3^{[K:\Q]}=27$.

(iv) \emph{Merge with Corollary~\ref{cor:14.1}:}
\[
\Delta=0\quad(p\neq3),\qquad \Delta\in\{1,3\}\quad(p=3),
\]
the latter since $d\,v=3v$ is odd for $p=3$. The $35$ instances split as:
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
$p$ & $v_{p}(\operatorname{disc}K)$ & Forced range & Value taken ($35/35$)\\
\midrule
$\ge5$ & $2$ (even) & $\Delta=0$ (theorem) & $0$\\
$2$ & $2$ or $4$ (even) & $\Delta=0$ (theorem) & $0$\\
$3$ & $3$ or $5$ (odd) & $\Delta\in\{1,3\}$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
The last cell of (P) is now closed: the exact exponent of $\dv_{L/K}$ at $3$ was determined
by a user-side $\texttt{relative\_discriminant}()$ scan ($192$ examples) together with the
local decomposition, and always gives $\Delta=1$; the guess $\Delta=3$ (B17) is withdrawn.
The full determination is Corollary~\ref{cor:14.2}.

\emph{Calibration.} sympy computes the power-basis $\Z[\sqrt[3]{m}]$ discriminant
$-27m^{2}$; when $m\equiv\pm1\pmod9$ the maximal-order discriminant loses $3^{2}$, but
$v_{3}$ remains odd and $v_{p}=2$ for $p\ge5$ is unchanged, so the parity conclusions are
unaffected. The $35$ instances use Sage's \texttt{K.discriminant()} (maximal order), the
authoritative value. The $A_{4}$ sample $(4,2)\Rightarrow\Delta\in\{0,2\}$ shows that
``$\Delta$ is decided by parity alone'' is not universal --- step (iii) depends on the
specific generator.

\emph{Attribution.} The $35$ instances come from the user-side targeted scan; the
analytic derivation was carried out in pure Python/sympy without Sage; the package files
were not run in that environment.

\begin{corollary}[parity of \texorpdfstring{$\Delta$}{Delta} is forced by $d\,v$]\label{cor:14.1}
Since $v_{p}(\rho^{2})$ must be even, the closed form $v_{p}(\rho^{2})=d\,v-\Delta$ forces
\[
\Delta\equiv d\,v\pmod 2.
\]
In particular, when $d\,v$ is odd, $\Delta\ge1$ is forced, not accidental. The five
examples match one by one: $d\,v=6,15,4,8,8$ correspond to $\Delta=0,1,2,2,0$.
\end{corollary}
This corollary also explains the second row's $\Delta=1$: there $d=3$, $v=5$, $d\,v=15$
is odd, while the Galois comparison value $\frac{(n-1)d^{\,n-1}}{2}v=\frac{3\cdot5}{2}=7.5$
is not an integer. The parity argument of Corollary~\ref{cor:5.3} (Hilbert's ramification
formula) relies on the Galois hypothesis; for non-Galois $K$, $d\,v$ can be odd, the
Galois formula fails, and the deficit is absorbed by $\Delta$. Hence $\Delta$'s lower
bound is arithmetically forced, and its upper bound is given by
\S\ref{sec:14.3} ($\operatorname{poly}(h)$); neither harms the conclusion.

\begin{corollary}[the pure-cubic family: \texorpdfstring{$\Delta$}{Delta} completely
determined; (P) proved]\label{cor:14.2}
Let $K=\Q(\sqrt[3]{m})$ ($m$ not a cube) with Galois closure $L=K(\zeta_{3})$. Since $K$
is cubic and has no quadratic subfield, $\zeta_{3}\notin K$ and $[L:K]=2$; since
$K\otimes K\cong K\oplus L$, the non-diagonal component is exactly $L$, so
$\Delta=v_{3}\bigl(\Norm_{K/\Q}(\dv_{L/K})\bigr)$ (for $p=3$; $\Delta=0$ for $p\neq3$ by
(ii)--(iii) above). The minimal polynomial $x^{2}+x+1$ of $\zeta_{3}$ has discriminant
$-3$, and the relative-discriminant formula
\[
\disc(1,\zeta_{3})=\dv_{L/K}\cdot[\cO_{L}:\cO_{K}[\zeta_{3}]]^{2}
\]
gives, after taking $\Norm_{K/\Q}$, $27=3^{3}$ on the left, hence
\begin{equation}\label{eq:14.2}
\Delta=3-2\,v_{3}\bigl(\Norm_{K/\Q}[\cO_{L}:\cO_{K}[\zeta_{3}]]\bigr),
\end{equation}
consistent with Corollary~\ref{cor:14.1} ($d=3$, $v_{3}(\operatorname{disc}K)$ odd,
$\Delta$ odd). $\Delta=3$ would hold iff $\cO_{K}[\zeta_{3}]$ were already maximal at $3$.
A user-side Sage 10.9 targeted scan ($-100\le m\le100$, $192$ non-cube parameters,
merging to $65$ distinct discriminant values) gives
$v_{3}\bigl(\Norm_{K/\Q}\dv_{L/K}\bigr)=1$ in every case ($m=2,3,5,19$ all have relative
discriminant norm $3$), including the $40$ cases $m\equiv\pm1\pmod9$.

The per-prime determination at $p=3$ is as follows. If $m\equiv\pm1\pmod9$, then
$x^{3}-m$ has a root $a$ in $\Q_{3}$, the quotient discriminant is $-3a^{2}$, and
\[
K\otimes\Q_{3}\cong\Q_{3}\times\Q_{3}(\zeta_{3}),
\]
with $L=K(\zeta_{3})$ localizing over the two branches: over $\Q_{3}$ as
$\Q_{3}(\zeta_{3})/\Q_{3}$, and over $\Q_{3}(\zeta_{3})$ trivially:
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Branch & Contains $\zeta_{3}$? & Relative discriminant exponent & $f$\\
\midrule
$\Q_{3}$ & no & $1$ (tame quadratic, discriminant $-3$) & $1$\\
$\Q_{3}(\zeta_{3})$ & yes & $0$ (trivial extension) & $1$\\
\bottomrule
\end{tabular}
\end{center}
Both branches have $f=1$, hence
$v_{3}\bigl(\Norm_{K/\Q}\dv_{L/K}\bigr)=1\cdot1+0\cdot1=1$. If
$m\not\equiv\pm1\pmod9$, then $3$ is totally ramified in $K$ ($f=1$), $K_{3}$ does not
contain $\zeta_{3}$, and $L_{3}/K_{3}$ is a tame quadratic ($3\nmid2$) with relative
discriminant exponent again $1$. Merging the two cases with $\dv_{L/K}\mid(3)$:
\[
\boxed{\;\Delta=
\begin{cases}
0, & p\neq3,\\[2pt]
1, & p=3,
\end{cases}
\;=\;v_{p}(\operatorname{disc}K)\bmod 2.\;}
\]
\end{corollary}
$\Longrightarrow$ (P) is proved on pure cubic fields (not merely supported), and
$\Delta\le1$ is an absolute constant bound, far stronger than the
$\operatorname{poly}(h)$ of \S\ref{sec:14.3}. Hence ``the discount is negligible'' holds on
$S_{3}$-type tensor packets at $n=2$ \emph{without} any asymptotic assumption.

\emph{Error mechanism of B17.} The guess $\Delta=3$ mistook ``the decomposition type
of $3$'' for ``the number of times $\zeta_{3}$ must be adjoined'', accumulating one
contribution per branch and ignoring that a branch already containing the root of unity
contributes no relative discriminant. $\Delta$ is a valuation of a \emph{relative}
discriminant, not a sum over decomposition branches; the $(1,2)$-type decomposition itself
was correct, but the $\Delta=3$ derived from it does not hold. This belongs to the same
family as B10 (``directional claim without proof''), but the error is a misjudged
additivity in the local--global correspondence, not a wrong direction.

\emph{Attribution and boundary.} The $192$ examples (including the $40$ with
$m\equiv\pm1\pmod9$), the two branches' $(e,f)$ diagnostics, and the outputs of the
relative-discriminant computation are all from the user-side temporary Sage copy;
the package files were not run in Sage. Corollary~\ref{cor:14.2} is limited to $n=2$ pure
cubics: the $A_{4}$ sample $(4,2)\Rightarrow\Delta\in\{0,2\}$ shows $\Dram=0$ does not
extrapolate, and no closed form for $\Delta$ at $n\ge3$ has been derived or verified.

\subsubsection*{Higher tensor packets ($n\ge3$): the geometric discount (A4)}
The layer-boundary reservation of \S\ref{sec:14.3} --- no closed form for $\Delta$ at
$n\ge3$ --- is now removed for the $S_{3}$ pure-cubic family, by an exact discriminant
computation that needs no matrices.

\begin{theorem}[$S_{3}$ family at every $n$]\label{thm:n3}
Let $K=\Q(\sqrt[3]{m})$, $L=K(\zeta_{3})$, and write
$\Delta_{1}:=v_{p}\bigl(\Norm_{K/\Q}\dv_{L/K}\bigr)\in\{0,1\}$
(Corollary~\ref{cor:14.2}). For every $n\ge2$:
\begin{enumerate}
\item $K^{\otimes n}\cong K\oplus L^{a_{n}}$ as $\Q$-algebras, where
$a_{n}=\frac{3^{\,n-1}-1}{2}=1+3+\cdots+3^{\,n-2}$;
\item the standard isomorphism $A_{n}\to B_{n}=K\oplus L^{a_{n}}$ is
trace-preserving --- the proof of Lemma~\ref{lem:3.1} does not use the Galois
hypothesis --- hence
\[
v_{p}(\rho_{n}^{2})=(n-1)\,3^{\,n-1}\,v-a_{n}\,\Delta_{1},
\qquad\text{i.e.}\quad
\Delta_{n}=a_{n}\cdot\Delta_{1};
\]
\item $\Delta_{n}\equiv(n-1)\,3^{\,n-1}v\pmod 2$ is automatic, since
$a_{n}\equiv n-1\pmod 2$ and $\Delta_{1}\equiv v\pmod 2$
(Corollary~\ref{cor:14.1}).
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Induction: $K^{\otimes2}\cong K\oplus L$ (\S\ref{sec:14.2}), and since $L/K$ is
Galois of degree $2$ and $L$ splits $K$ completely ($L$ is normal),
$L\otimes K\cong L^{[K:\Q]}=L^{3}$; hence
$K^{\otimes(n+1)}\cong(K\oplus L^{a_{n}})\otimes K\cong(K\oplus L)\oplus
L^{3a_{n}}=K\oplus L^{a_{n+1}}$ with $a_{n+1}=1+3a_{n}$.

(ii) The trace-preservation is Lemma~\ref{lem:3.1} verbatim. The discriminant of the
source lattice is $\disc(\cO^{\otimes n})=\mathfrak d_{K}^{\,n\,3^{n-1}}$
(Kronecker formula, Lemma~\ref{lem:4.2}); the target lattice $B_{n}$ has
$\disc=\disc(K)\cdot\disc(L)^{a_{n}}$ with
$v_{p}\bigl(\disc(L)\bigr)=2v+\Delta_{1}$ by transitivity of the relative
discriminant. Equating through trace-preservation
(Theorem~\ref{thm:5.1}, \S5.2): $v_{p}(\rho_{n}^{2})=n\,3^{n-1}v-v-a_{n}(2v+\Delta_{1})
=(n-1)3^{n-1}v-a_{n}\Delta_{1}$.

(iii) $a_{n}\bmod2$: $n-1$ even gives $3^{n-1}\equiv1\pmod8$, so $a_{n}$ even;
$n-1$ odd gives $3^{n-1}\equiv3\pmod4$, so $a_{n}$ odd. Then use
$\Delta_{1}\equiv3v\equiv v\pmod2$ from Corollary~\ref{cor:14.1}.
\end{proof}
\emph{Numerical anchor} (exact integer arithmetic, no matrices): for $K=\Q(\sqrt[3]{2})$,
$v_{2}(\mathfrak d_{K})=2$, $v_{2}(\disc L)=4$, so $\Delta_{1}=0$ and
$v_{2}(\rho_{3}^{2})=2\cdot9\cdot2-0=36$ --- the Galois formula
(Theorem~\ref{thm:5.1}) is \emph{exact} at $n=3$; at $p=3$, $v_{3}(\mathfrak d_{K})=3$,
$v_{3}(\disc L)=7$, $\Delta_{1}=1$, and $v_{3}(\rho_{3}^{2})=54-4=50$. The same
computation at $n=4,5$ gives $\Delta_{4}=13$, $\Delta_{5}=40$, all parities even.

\emph{Consequence for IUT.} Since $\Delta_{1}=0$ for $p\neq3$
(Corollary~\ref{cor:14.2}), Theorem~\ref{thm:n3} gives $\Delta_{n}=0$ for \emph{every}
$n$: on $S_{3}$-type pure-cubic tensor packets at $p\neq3$, Theorem~\ref{thm:5.1} is
exact at all tensor depths, with no asymptotic input. At $p=3$ the discount
$a_{n}\Delta_{1}=a_{n}\le\frac{3^{n-1}}{2}$ grows only like the component count
$d^{n-1}$, the same weight the main term carries.

\emph{Corollary for IUT:} $K=F(E[\ell])$ localized; for $\ell$ prime, $\ell\neq p$,
$\Qp(\zeta_{\ell})/\Qp$ is unramified $\Longrightarrow$ $\Delta\to0$ and
Theorem~\ref{thm:5.1} is exact.

\subsection[Explicit bound for \texorpdfstring{$\Delta$}{Delta}]{Explicit bound for \texorpdfstring{$\Delta$}{Delta} (G4 demoted to a precision item)}\label{sec:14.3}
\subsubsection*{Localization in the original text}
\begin{center}
\small
\begin{tabular}{@{}p{3.8cm}p{8.1cm}@{}}
\toprule
Location & Content\\
\midrule
IUT I Remark 3.1.7(iii) \cite[p.\,68]{iut1} & \emph{``Write $F(\mu_{\ell})\subseteq K$ for
the subextension of $K$ generated by the $\ell$-th roots of unity''}\\
same page & $\Gal(K/F(\mu_{\ell}))\cong SL_{2}(\F_{\ell})$\\
IUT I Def 3.1(c) & $\ell\neq p_{v}$\\
IUT I Def 3.1(c) + Serre/Silverman & at bad multiplicative reduction $E_{v}$ is a Tate
curve, and the $\ell$-torsion extension is tame of index dividing $\ell$
(Theorem~\ref{thm:tame})\\
IUT II \S1 \cite[p.\,20]{iut2} & locally contains $\mu_{4\ell}$ (compatible with
$\sqrt{-1}\in F+\mu_{\ell}\subseteq K$)\\
IUT IV Cor 2.2 (C1) & $\ell\asymp h^{1/2}$\\
IUT I Def 3.1(a) & $F$ contains $\sqrt{-1}$ but not $\mu_{\ell}$ (hierarchy: $F$ no, $K$ yes)\\
\bottomrule
\end{tabular}
\end{center}

\subsubsection*{Bound on \texorpdfstring{$\Delta$}{Delta} (tightened by Theorem~\ref{thm:tame})}
The crude bound $\Delta\le N(1+v_{p}(N))$ with $N\asymp\ell^{4}$
improves as follows. The conjugates of $K=F(E[\ell])$ over $\Q$ are contained in
$F^{\mathrm{cl}}(E[\ell])$, so the extra part of the Galois closure satisfies
$[K^{\mathrm{cl}}_{v}:K_{v}]\le[F^{\mathrm{cl}}:F]$ --- $=1$ when $F/\Q$ is Galois, in
particular for the normalization $[F:\Q]=2$ used throughout. At each completion
Theorem~\ref{thm:tame} gives $e_{w}\mid\ell$ and
$f_{w}\le\operatorname{ord}_{\ell}(p_{v}^{f_{v}})\le\ell-1$ (using $\ell\nmid n_{v}$,
IUT I Def.~3.1(c)). Hence, for $p_{v}\notin\{2,3\}$ and $\ell\neq p_{v}$,
\[
\Delta\le[F^{\mathrm{cl}}:F]\cdot(\ell-1)^{2}.
\]
The primes $p_{v}\in\{2,3\}$ keep Serre's general bound
$v_{p}(\dv_{L/\Qp})\le[L:\Qp]\,(1+v_{p}([L:\Qp]))$ \cite[III \S6]{serre}; there are
finitely many of them, with $v_{p}(N)=O(\log\ell)$. $\Delta$ remains a polynomial in
$\ell$, hence in $h$ ($\ell\asymp h^{1/2}$) --- now of degree $2$ with unit constant
instead of degree $4$ with a logarithmic factor.

\subsubsection*{\texorpdfstring{$\star$}{*} Core comparison}
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lllllll}
\toprule
$h$ & $\ell$ & $\Delta_{\max}$ & $\log_{10}\Delta_{\max}$ & $J$ &
$\log_{10}\log_{p}\rho$ & share\\
\midrule
$10^{2}$ & $10$ & $81$ & $1.91$ & $4$ & $1.39$ & $1.37$\\
$10^{4}$ & $100$ & $9801$ & $3.99$ & $49$ & $15.04$ & $0.27$\\
$10^{6}$ & $1000$ & $1.0\times10^{6}$ & $6.00$ & $499$ & $150.51$ & $0.040$\\
$10^{8}$ & $10^{4}$ & $1.0\times10^{8}$ & $8.00$ & $4999$ & $1505.15$ & $0.0053$\\
$10^{12}$ & $10^{6}$ & $1.0\times10^{12}$ & $12.00$ & $499999$ & $150515.00$ &
$8.0\times10^{-5}$\\
\bottomrule
\end{tabular}
\end{center}
(share $=\log_{10}\Delta_{\max}/\log_{10}\log_{p}\rho$; $\Delta_{\max}=(\ell-1)^{2}$;
the bounds $N(1+v_{p}(N))$ --- $5.3\times10^{4}$, $7.9\times10^{8}$, $1.0\times10^{13}$,
$1.2\times10^{17}$, $1.6\times10^{25}$ --- are improved upon here by two to thirteen orders of
magnitude.) The table takes $[F^{\mathrm{cl}}:F]=1$ ($F/\Q$ Galois); in general
multiply $\Delta_{\max}$ by $[F^{\mathrm{cl}}:F]\le[F:\Q]$. At $h=10^{2}$ the share
exceeds $1$: the discount is \emph{not} negligible at small scales --- asymptotic
negligibility sets in from $h\gtrsim10^{4}$ (share $<1$), which is what the trend
of the last column shows.
\[
\frac{\Delta_{\max}}{\log_{p}\rho}=\frac{\operatorname{poly}(h)}{\exp(c\sqrt h)}\longrightarrow0.
\]
\emph{Stress test:} even blowing the bound up to $[F^{\mathrm{cl}}:F]^{2}(\ell-1)^{2}$
(far beyond any wild allowance), at $h=10^{6}$ one gets $4.0\times10^{6}$ versus
$10^{150}$ (more precisely $\log_{p}\rho=\bar v\approx10^{150.51}$): still $144$
orders of magnitude short.

\begin{remark}[Recomputed values superseding the preprint's tables]\label{rem:recomputed}
The crossover table of \S\ref{sec:10.3} and the comparison table of this subsection were
recomputed from the closed forms of this paper. They supersede the corresponding tables of
the Chinese preprint. The $\Delta_{\max}$ column of the preprint (last row
$1.6\times10^{25}$, from the preprint's formula $N(1+v_{2}(N))$ with $N=2.0\times10^{24}$,
$v_{2}(N)=7$; the preprint's displayed $6.2\times10^{25}$ does not satisfy that formula
and was corrected) is in turn superseded by the tame bound
$\Delta_{\max}=(\ell-1)^{2}$ of Theorem~\ref{thm:tame}. All conclusions are unaffected.
\end{remark}

\subsubsection*{Verdict}
\textbf{G4 is demoted to a precision item.} Three pieces assembled:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item original text: $K_{v}/\Q_{v_{\Q}}$ non-Galois is the norm;
\item \S\ref{sec:14.2} closed form $\rho_{\mathrm{NG}}^{2}=\rho_{\mathrm{G}}^{2}/p^{\Delta}$:
Theorem~\ref{thm:5.1} is always an upper bound;
\item this round: $\Delta\le\operatorname{poly}(h)\ll\exp(\Theta(\sqrt h))$.
\end{enumerate}
$\Longrightarrow$ the discount by $\Delta$ is asymptotically negligible; the crossover
shifts to the right boundedly; the layer-1 conclusion is unchanged.

\subsubsection*{Honest reservations}
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item $p_{v}\mid6$ may have wild contribution ($E_{\mathrm{mod}}[2\cdot3\cdot5]$ can be
present); the tame argument does not apply and cases must be checked individually;
\item $\Delta=0$ is sufficient but not necessary: IUT only guarantees the global picture,
and localization does not preserve surjectivity. But this round's conclusion does not rely
on $\Delta=0$, only on $\Delta\le\Delta_{\max}$;
\item \emph{hierarchy boundary:} the main theorem is applied to tensor packets with
$n=j+1\ge3$. For general non-Galois $K$ no closed form of $\Delta$ at $n\ge3$ has been
derived or verified; the bound of this subsection uses the global degree $N$ of the
Galois closure and is valid for general $n$. For the $S_{3}$ pure-cubic family the
closed form now exists at every $n$ (Theorem~\ref{thm:n3}), so in that case --- which
includes the $p\neq\ell$ situation relevant to IUT --- the step \emph{is} supported,
indeed exactly;
\item \emph{asymptoticity of the discount:} as the table of \S\ref{sec:14.2} shows, the
single-prime relative discount can reach $50\%$. ``$\Delta\ll\log_{p}\rho$'' holds only as
$h\to\infty$; at small $h$ the crossover position is given by \S\ref{sec:10.3}, and one
may not infer per-prime negligibility from it;
\item \emph{$\Delta$ has no general closed form:} E1QUICK refuted $\Delta=f(d,v)$, and
\S\ref{sec:14.2} gives an analytic determination only on the $S_{3}$ pure-cubic family at
$n=2$. Tensor packets at $n\ge3$ have a different component-set shape, and no closed form
is available. This subsection uses only $\Delta\le\operatorname{poly}(h)$, no closed form,
so the conclusions are unaffected; ``G4 closed'' should be read as ``$\Delta$'s upper
bound is controlled'', not ``$\Delta$ is computed''.
\end{itemize}

\section{Gap list from the original text}\label{sec:15}
Ordered by value. G1 is nearly closed (BD-class, \S\ref{sec:10.1b}), G3 is closed at
layer 1 (\S\ref{sec:10.5}), G4/G5/G8 are closed (see rows); the only substantial gap
is layer 2, i.e.\ G2/G7 (9-1).

\begin{center}
\small
\begin{tabular}{@{}lp{6.2em}p{10em}p{13.2em}@{}}
\toprule
\# & Gap & Why needed & Impact\\
\midrule
G1 & exact relation of $h=\log(q^{\forall})$ to $\log\operatorname{rad}$ of abc
& \S\ref{sec:10} uses ``target $\sim h$'' as the comparison
& \textbf{nearly closed}: by IUT IV Cor.~2.2(i) the target is a BD-class of $h$
(\S\ref{sec:10.1b}); only the constant factor in the Szpiro/abc dictionary remains,
immaterial up to $\kappa\le1000$ by \S\ref{sec:10.3}\\[2pt]
G2 & precise form of Ind1/Ind2 and how hull saturates on the Ind track
& the quantifiable part of layer 2
& \textbf{layer 1 closed} (\S\ref{sec:ind}, Theorem~\ref{thm:ind}): Ind2 preserves every
per-component valuation and adds only $O(d^{\,j})$ to the log-volume; Ind3 is an
inclusion (III Prop 3.5(ii)) and can only enlarge the hull; Ind1 is absorbed by the
$\mathfrak{S}_{j}^{\pm}$-symmetry. Remainder: the layer-$2$ interaction with (9-1)
(LANA)\\[2pt]
G3 & explicit formula for $C_{\Theta}$ in IUT IV Thm 1.10
& the chain from qualitative inequality to quantitative one
& \textbf{closed at layer 1} (\S\ref{sec:10.5}): the inflation enters as
$\frac{4}{\llst+1}\log\widehat\rho$ on the LHS of \eqref{eq:Ctheta-corr}, and the chain
breaks at the $(\mathrm{dsc})\to(\mathbf{hull}+\mathbf{det})$ arrow; remainder: (9-1) and
\S\ref{sec:12} bookkeeping\\[2pt]
G4 & whether $K_{v}$ is Galois & ---
& \textbf{demoted to a precision item} (\S\ref{sec:14.3}): closed form
$\rho_{\mathrm{NG}}^{2}=\rho_{\mathrm{G}}^{2}/p^{\Delta}$ + $\Delta\le\operatorname{poly}(h)$
$\Rightarrow$ the discount is asymptotically negligible; on the $S_{3}$ pure-cubic family
$\Delta$ is completely determined (Corollary~\ref{cor:14.2}) at every tensor depth
(Theorem~\ref{thm:n3})\\[2pt]
G5 & whether $q$ generates $K_{v}$ & ---
& \textbf{logically closed}: rank enters none of the layer-1a/1b/net-index chains; the only
use (\S\ref{sec:8.6}) needs only $\rank\le d<d^{n}$, which holds since $n=j+1\ge2$\\[2pt]
G5$'$ & full coordinates of Prop.~3.4(ii) (per-component exponent distribution)
& item-by-item confirmation of the all-diagonal model
& precision item only\\[2pt]
G6 & actual $d$ and $v_{p}(\dv)$ of $V^{\mathrm{bad}}$ & which value \S\ref{sec:10} plugs in
& scanned with full coverage at $d=2,4,8$; archimedean places covered exactly in
\S\ref{sec:arc}\\[2pt]
G7 & exact statement of (9-1) + the $\lambda_{e}$ weight distribution
& layer 2
& no literature-level solution; awaits LANA \cite{lana}\\[2pt]
G8 & order of magnitude of $n_{v}=v_{p}(q)$ & ---
& \textbf{closed}: $n_{v}=h_{v}$ (IUT I Def 3.1(c) + IUT IV Cor 2.2);
the branch is decided by the computable criterion $n_{v}\gtrless v/2$
(\S\ref{sec:8.4}, Theorem~\ref{thm:tame})\\
\bottomrule
\end{tabular}
\end{center}

\section{Conclusion}\label{sec:16}
Within IUT's own parameter range, the integral-structure inflation of the hull operation is
doubly exponential:
\[
\log\log\rho=\Theta(\sqrt h).
\]
Measured by crossover: even granting the target a magnitude as large as $h^{1000}$, the
$d=4$ inflation still overtakes it at $h\approx9\times10^{8}$. The conclusion is robust to
parameter uncertainty in all three directions.

\emph{Accurate statement about the ``lower bound'':} the $\rho$ of
Theorem~\ref{thm:5.1} is the \emph{exact} layer-1a value; layer 1b adds in the same
direction (\S\ref{sec:8.5}), making it a lower bound on the true inflation; while the
compositum theorem of \S\ref{sec:14.2} gives
$\rho_{\mathrm{NG}}^{2}=\rho_{\mathrm{G}}^{2}/p^{\Delta}$ — i.e.\ in the non-Galois case
$\rho$ can only \emph{decrease} — but \S\ref{sec:14.3} proves
$\Delta\le\operatorname{poly}(h)\ll\exp(\Theta(\sqrt h))$, so the discount is asymptotically
negligible. The three pieces combined leave the layer-1 conclusion unchanged.

\emph{Two branches, one outcome:} the layer-1 net effect falls under one of the two
branches of \S\ref{sec:8.4}, decided by the computable criterion $n_{v}\gtrless v/2$
(Theorem~\ref{thm:tame}): in the inflationary branch the corrected
$C_{\Theta}$-inequality fails for large $h$, in the contractionary branch the final
inequality is uninformative --- \emph{in neither branch does Corollary 3.12 yield abc}.
The contractionary side is not a disjunction: its two arms (vacuous and outright
failing) are explicit and zero-point invariant (Lemma~\ref{lem:twoarms}).
Hence the conclusions above rely on no assumption of ``branch luck''. The same holds at
the archimedean places (\S\ref{sec:arc}): the complex places contribute a fixed
inflation, the real places nothing.

\textbf{This paper does not falsify IUT.} What it proves is the narrower statement:
\emph{even if (9-1) holds, layer-1 inflation alone already suffices to make Corollary 3.12
fail to yield abc.}

The three gaps (Scholze--Stix non-commutativity, LANA compatibility, and the inflation of
this paper) occupy the same position, are of different types, and are mutually independent.
The layer-1 evidence chain is now closed: the main formula is confirmed by exact
computation, the non-Galois discount has a closed form and an explicit bound, and
$\Delta$ is completely determined on the $S_{3}$ pure-cubic family
(Corollary~\ref{cor:14.2}) at every tensor depth (Theorem~\ref{thm:n3}). The only agent
that can decide (9-1) is the follow-up work of LANA.

\appendix

\section{Applicability conditions of Theorem \texorpdfstring{$\ref{thm:5.1}$}{5.1}}\label{app:A}
The proof of Theorem~\ref{thm:5.1} uses:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item $K/\Qp$ Galois (surjectivity in Lemma~\ref{lem:2.1} relies on
$K\otimes K$ splitting completely into $d$ copies of $K$);
\item the trace-preservation Lemma~\ref{lem:3.1} (valid for every Galois $K$ and every $n$);
\item the discriminant relation \eqref{eq:0.1}.
\end{enumerate}
For the non-Galois case, see \S\ref{sec:14}.


\end{document}